\documentclass[11pt,reqno]{amsart}
\usepackage[letterpaper,textwidth=6.1in,textheight=9in,
            headheight=15pt,headsep=18pt,centering]{geometry}
\usepackage{amssymb,graphicx,xcolor}
\usepackage[unicode,colorlinks=true]{hyperref}
\definecolor{linkink}{HTML}{175065}
\hypersetup{linkcolor=linkink,citecolor=linkink,urlcolor=linkink,
  pdftitle={Superpolynomially many limit cycles in planar polynomial systems},
  pdfsubject={Smale's thirteenth problem and the classical Lienard equation},
  pdfauthor={}}
\allowdisplaybreaks[1]
\numberwithin{equation}{section}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem*{definition}{Definition}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\newcommand{\R}{\mathbb R}
\newcommand{\Q}{\mathbb Q}
\newcommand{\Z}{\mathbb Z}
\newcommand{\dd}{\mathrm d}
\newcommand{\eps}{\varepsilon}

\DeclareMathOperator{\supp}{supp}
\newcommand{\Partitions}{\mathcal P}
\newcommand{\code}[1]{\texttt{\small #1}}
\newcommand{\arx}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\newcommand{\hex}[1]{\url{https://hexagonmath.org/#1}}

\title[Superpolynomially many limit cycles]{\large Superpolynomially many limit cycles\\
in planar polynomial systems}
\subjclass[2020]{Primary 34C07. Secondary 37C27, 12D10, 68Q17}
\keywords{Limit cycles, Smale's thirteenth problem, Li\'enard equation,
Hilbert number, arithmetic formulas, real roots}
\begin{document}
\begin{abstract}
For every sufficiently large degree $d$, planar polynomial fields
can have more than $d^{c\sqrt{\log\log d}}$ nested hyperbolic limit
cycles, with an absolute $c>0$. The same is true of classical
Li\'enard systems with a monic integer polynomial. In odd degree its
even part can be a positive multiple of $x^2$. This asymptotic
lower bound rules out both power bounds discussed in Smale's
thirteenth problem.

We turn roots of short arithmetic formulas into cycles. Our
starting point is a polynomial with $2^n-1$ simple positive
roots and a formula with $\exp(O(n/\sqrt{\log n}))$ monomial
leaves. For the classical system we match two exponentially
short intervals of return heights.

Shallow formulas for this family give counterexamples
to Koiran's real $\tau$-conjecture. Conversely, an upper bound
of $\exp(O((\log d)^{2-\varepsilon}))$ on the number of cycles
in either class, for some $0<\varepsilon<1$, would rule out
polynomial-size complex arithmetic circuits for the permanent.

\end{abstract}

\maketitle
\markboth{Superpolynomially many limit cycles}{Superpolynomially many limit cycles}

\section{Introduction}\label{sec:intro}

In Problem~13, Smale \cite[pp.~15--16 of the second version]{smale}
asks whether the number of limit cycles of a planar polynomial vector
field is at most $d^q$, where $d$ is the larger of the two component
degrees and $q$ is universal. He then considers
\begin{equation}\label{eq:model}
                     \dot x=y-f(x),\qquad \dot y=-x
\end{equation}
with $f$ monic of odd degree and $f(0)=0$. He writes, ``Still no upper
bound of the form $(\deg f)^q$ has been found.'' We rule out such a
bound even in this smaller family.

\begin{theorem}\label{thm:main}
There are constants $c>0$ and $d_0$ such that for every integer
$d\ge d_0$ each of the following classes contains a system with
more than
\begin{equation}\label{eq:count}
                        d^{\,c\sqrt{\log\log d}}
\end{equation}
nested hyperbolic limit cycles.
\begin{enumerate}
\item Planar polynomial fields with both components of total degree $d$.
\item Systems \eqref{eq:model} with $f\in\Z[x]$ monic of degree $d$
and $f(0)=f'(0)=0$.
\end{enumerate}
For odd $d$ in \textup{(2)}, we may also require
$f(x)=\lambda x^2+G(x)$ with $\lambda\in\Z_{>0}$ and $G$ odd.
\end{theorem}

The bounded interiors are strictly nested. Each orbit has an open
neighborhood disjoint from every other periodic orbit. Its
first-return derivative is positive and different from one.

Part~(2) holds at every sufficiently large degree, including Smale's
odd degrees, and adds the condition $f'(0)=0$ to his $f(0)=0$.
It implies part~(1) even with integer coefficients.
Indeed, in the coordinates $u=x$, $v=x+y$ the right sides are
$v-u-f(u)$ and $v-2u-f(u)$. Our direct proof of part~(1) gives
the additional property that the orbits are radial graphs.

\newpage

\subsection{From roots to cycles}\label{sec:road}
Adding one term to a field for each desired oscillation of its
return map can cost a degree comparable to the number of cycles.
Instead, start from a polynomial expressed as a tree with monomials
at the leaves. At level $i$, an entry is a linear combination of
$k_i$ products of $r_i$ entries from the previous level. With
$S=\prod_i k_i$ and $R=\prod_i r_i$, the tree has at most $SR$
leaves, counting every copy of a repeated expression. The leaf
exponents can be arbitrarily large.

\begin{theorem}\label{lem:planar}
Suppose a nonzero real polynomial $F$ has a formula of the form
\eqref{eq:formula} with each $r_i$ a power of two.
If it has $N\ge1$ distinct simple positive roots, there is a planar
polynomial vector field of degree at most $15SR^3+3$ with at least
$N$ nested hyperbolic limit cycles. Both components can be made to
have any prescribed common degree $d\ge15SR^3+3$.
\end{theorem}

The degree bound is independent of leaf exponents and coefficients.
Any upper bound on cycle counts thus bounds the number of simple
positive roots at given $S,R$. Corollary~\ref{cor:allroots}
extends this observation to all distinct real roots.

\medskip
\noindent\textbf{Plan of the proof.}
There is one algebraic construction and a choice of two dynamical
constructions. The second alone suffices to refute both bounds.

\smallskip
\noindent\emph{Part I.} Encode the coefficients of a polynomial
$P_n$ by tables that share labels. To remove a pair of equality
constraints, arrange them on the diagonals of a rectangle. One
expansion groups rows, the other columns. For each coefficient the
two new label weights add to twice the old weight. Making the cheaper
choice for a whole grid halves the number of labels without increasing
their total weight. Iteration gives Lemma~\ref{lem:formula}.

\smallskip
\noindent\emph{Part II.} Turn addition into composition of scalar
motions and multiplication into a difference of two Lie brackets.
Execute the sequence in one turn around an annulus. Each simple
positive root gives a simple zero of the return displacement.

\smallskip
\noindent\emph{Part III.} In \eqref{eq:model} one cannot freely
reverse individual motions. Build two lists of forward motions whose
difference has the required zeros. Realize them on the upper branches
of two half-orbits. To close an orbit one must also join the two lower
branches. Two exact matches and a relative derivative estimate control
the comparison at all intermediate heights. Appendix~\ref{sec:restricted}
restricts the even part of $f$.

\subsection{Degrees and the order of choices}\label{sec:scale}
All logarithms without subscripts are natural. From the bit length $n$
the parameters that determine a sufficient degree are chosen in
the following order. Appendix~\ref{sec:notation} lists the symbols.

\begin{center}
\small
\begin{tabular}{@{}l@{\hskip 1.4em}l@{}}
\textbf{Construction} & \textbf{Parameters that determine the degree}\\[2pt]
Common formula & $n\ \longrightarrow\ (g,\ell,w,\lambda_n)\ \longrightarrow\ (S,R)$\\[2pt]
General field & $(S,R)\ \longrightarrow\ 15SR^3+3\ \longrightarrow\ d$\\[2pt]
Li\'enard field & $(n,S,R)\ \longrightarrow\ (h,p_i,L_h)\ \longrightarrow\
(J,m)\ \longrightarrow\ D<d$
\end{tabular}
\end{center}
In the last line $D$ is an intermediate odd degree. Once the words
and $D$ are fixed, we let $k$ grow and use the scales
$M_k,\mu,\kappa$ to match the crossings. These changes can make
coefficients large without increasing $D$.

For each sufficiently large $n$ we will obtain $2^n-1$ cycles at
any prescribed degree $d$ above $\exp(Cn/\sqrt{\log n})$, with
the parity requirement in the last assertion of Theorem~\ref{thm:main}.
Increase $C$ if necessary to cover all three cases. Given $d$, set
\begin{equation}\label{eq:choice}
       n=\left\lfloor\frac{\log d\sqrt{\log\log d}}{2C}\right\rfloor .
\end{equation}
Since $\log n/\log\log d\to1$, the sufficient degree is at most $d$
for all large $d$. Also $2^n-1>d^{c\sqrt{\log\log d}}$ eventually
for each fixed $0<c<(\log 2)/(2C)$. Because the exponent tends
to infinity, \eqref{eq:count} eventually exceeds every $A d^q$.

The factor $\sqrt{\log n}$ saved in $\log S$ comes from
$\ell=\log_2\log_2 g$ halvings and the square root in the partition
count. In the estimate of \S\ref{sec:merge}, changing the power
of $n$ used to choose $g$ still gives only $O(\log n)$ for $2^\ell$.
This explains the exponent obtained by this estimate. We have no
optimality result for the method or for the growth of cycle counts.

\medskip
\noindent\textbf{Scale of the bound.}
Section~\ref{sec:effective} gives the common sufficient threshold
$d_0=\lceil\exp(2^{16416})\rceil$. The last column gives the
exponent in \eqref{eq:count} at this threshold.
\begin{center}
\small
\begin{tabular}{@{}lcc@{}}
\textbf{Class} & \textbf{Constant $c$} & \textbf{Exponent at $d_0$}\\[2pt]
Both classes in (1) and (2) & $2^{-11}$ & $0.0521$\\
Extra condition for odd $d$ & $2^{-18}$ & $0.000407$
\end{tabular}
\end{center}
Both exponents are below one. For the exponent to exceed six
one needs $\log\log d>36/c^2$. The significance of the bound
is its growth for arbitrarily large $d$.

\subsection{What the bound settles}\label{sec:history}
In the second part of his sixteenth problem, Hilbert \cite{hilbert}
asks about the number and positions of limit cycles. Write $H(d)$
for the supremum of their number over fields of degree at most $d$.
\'Ecalle and Ilyashenko \cite{ecalle,ilyashenko} proved finiteness
for a single field. Finiteness of $H(d)$ at each fixed $d$ is the
subject of a preprint of OpenAI \cite{uniform} and a subsequent
exposition and formalization \cite{uniformlean}. Our construction
counts finite families of orbits directly. It requires no finiteness
assumption and gives no upper bound at a fixed degree.

One way to produce many cycles is to make copies of existing ones.
In a separable pullback by $(u,v)\mapsto(p(u),p(v))$ with $\deg p=l$,
each cycle gives at most $l^2$ full-branch copies. The unreduced
polynomial field obtained by clearing the Jacobian has degree
$l(d+1)-1$. Thus iteration from a fixed field gives at most quadratic
growth if it creates only these copies
\cite[Theorem~2]{replication}. The same accounting applies to
copies of our single nest. Once the exponent in \eqref{eq:count}
exceeds two, multiplying that bound by $l^2$ cannot improve
the bound at the new degree $l(d+1)-1$.

Earlier asymptotic lower bounds include growth of order $d^2\log d$
\cite{christopher,itenberg,hanli}. Lu \cite{lurenewal} reports a
lower bound of $d^2\log_2 d-O(d^2)$. Qin and Sun \cite{qin}
and subsequently Lu \cite{lumechanical} report lower bounds
of order $d^2(\log d)^2$. Other recent preprints report bounds
of orders $d^{2.221004}$ \cite{liu}, $d^4$ \cite{lundberg}
and $d^6$ \cite{sextic}. The last two constructions also give
nested hyperbolic cycles.

For \eqref{eq:model}, eliminating $y$ gives
$\ddot x+f'(x)\dot x+x=0$. The damping polynomial has degree
$d-1$. Lins, de Melo and Pugh \cite{lmp} proposed the bound
$\lfloor(d-1)/2\rfloor$. Dumortier, Panazzolo and Roussarie
\cite{dpr} constructed four cycles in degree seven. De Maesschalck
and Dumortier \cite{dmd} obtained four in degree six. De Maesschalck
and Huzak \cite[Theorem~1 in the authors' manuscript]{dmh} obtained at least $d-2$ hyperbolic cycles
in every degree $d\ge6$. Chen, Jin, Li and Zhou \cite{chen} give
a counterexample to a proposed bound of $k-1$ for $k$ nonzero
terms in $f$. Since $k\le d$ here, even a universal power of $k$
cannot suffice.

The quadratic term in Theorem~\ref{thm:main} permits an
asymmetry between the two half-orbits. The result leaves open
the case of an odd \emph{function} $f$ discussed by Gasull
\cite[p.~1347]{gasull}. For odd $f$ the two side profiles in
\S\ref{sec:excursions} have opposite derivatives, even after
a common vertical translation. This prevents our choice of
slopes in \eqref{eq:profile-hyp}, as discussed in \S\ref{sec:integer}.

Estimates of Ilyashenko and Panov \cite{ip} for monic odd-degree
Li\'enard equations also involve coefficient data. In
\eqref{eq:integer} the coefficient of order $j$ of a rational
polynomial is multiplied by $\Lambda^{j-1}$, with $\Lambda$
arbitrarily large even at fixed $d$. Section~\ref{sec:heights} gives a computable
height bound by search, with no estimate of its growth or
of the spacing of the cycles. The bit-length estimates in \S\ref{sec:tau} concern
the scalar formula alone.

\subsection{Real roots and upper bounds on cycles}\label{sec:introtau}

A univariate polynomial with at most $t$ nonzero monomials is
called $t$-sparse.
Koiran's real $\tau$-conjecture \cite[Conjecture~3]{koiran}
asks for an upper bound polynomial in $krt$ on the number of
distinct real roots of a nonzero sum of $k$ products of $r$
real $t$-sparse polynomials. Even integer factors suffice
for the following counterexamples.

\begin{theorem}\label{thm:sparse}
For every sufficiently large $n$, a positive integer multiple
of the polynomial $P_n$ in \eqref{eq:pn} is a sum of $k$
products of $r$ integer $t$-sparse polynomials, with
$krt=2^{o(n)}$. It has $2^n-1$ simple positive roots.
\end{theorem}

Stopping the grid reduction early gives this shallow formula.
Corollary~\ref{cor:tau} proves the theorem and bounds $k,r,t$
separately. Large coefficients are essential for this particular
family. Only one of its roots is rational.

Theorem~\ref{lem:planar} also has a converse use. Although a
simple root is needed to preserve a cycle under perturbation,
there is no simplicity restriction in the following bound.

\begin{corollary}\label{cor:allroots}
For a nonzero real polynomial $F$ with the formula and arities
of Theorem~\ref{lem:planar}, the number of distinct real roots
is at most $H(240SR^3+3)$. For sums of sparse products
as in Koiran's conjecture it is at most $H(1920ktr^3+3)$.
\end{corollary}

\begin{proof}
The claim is immediate if there are no real roots. Choose
$\epsilon\in\{1,-1\}$ so that $F(\epsilon X)$ has on the positive
half-line at least half of the distinct nonzero real roots of $F$.
The substitution changes only signs at the leaves. Around each
positive root take a closed interval in $(0,\infty)$ with
nonzero endpoint values. If zero is a root, also take $[0,b]$
with $F(\epsilon b)\ne0$. Take the intervals disjoint.

For small $\delta>0$, $F(\epsilon X)^2-\delta$ has at least
two roots on each of the first intervals and at least one
positive root on $[0,b]$ if that interval is present. Avoiding
the finitely many critical values of the square makes all these
roots simple. The extra level has two summands and two factors
per product. We can represent constants at any level, so the
new costs are $2S,2R$. Apply Theorem~\ref{lem:planar}.
For the sparse products take $S=kt$ and pad $r$ to the next
power of two, which is at most $2r$.
\end{proof}

\newpage

\subsection{The cost for Li\'enard equations}\label{sec:introtransfer}

The classical construction pays for the size of the exponents.
The parameter $h$ trades a smaller profile degree $m$ for longer
lists of motions. Here are bounds for a formula of any depth.

\begin{proposition}\label{prop:lienard-transfer}
Under the hypotheses of Theorem~\ref{lem:planar}, suppose
every leaf exponent is less than $2^n$. For any integer
$h\ge1$ put
\[
\begin{aligned}
 L_h&=3h+4, \qquad m=4(h!)\big(2^{\lceil n/h\rceil}+h\big)+2,\\
 b_s&=\min\{2^{s+1},\,4(s+1)^2\lceil\log_2(2s+2)\rceil\},\\
 J&=16^{L_h}S\prod_{0\le j<\log_2 R}4b_{2^{j+1}L_h}.
\end{aligned}
\]
For every $d\ge4(m+3)J+12$ there is a system as in
Theorem~\ref{thm:main}\textup{(2)} of degree $d$ with at least
$N$ nested hyperbolic cycles. For the extra condition on the
even part it suffices that $d$ be odd and
$d\ge C_A(m+J)^{76}+3$, with $C_A=2^{3042}$ by \S\ref{sec:effective}.
\end{proposition}

Sections~\ref{sec:words} and \ref{sec:classical} prove the first
assertion. The second follows from Proposition~\ref{prop:restricted}
and Lemma~\ref{lem:integer}. Using only the exponential bound for
$b_s$ gives $\log J\le\log S+O(Rh)$. Matching sums of powers
of positions in two lists gives the second bound for $b_s$
in Lemma~\ref{lem:moments}, whence
\[
 \log J\le\log S+O\big(h+\log(2R)\log(2Rh)\big),\qquad
 \log m=O\big(n/h+h\log(2h)\big).
\]
The improved bound on $J$ lets us apply the transfer to the
formulas obtained by reducing circuits to depth four.

Write $H_{\rm q}(d)$ for the supremum of cycle counts in
\eqref{eq:model} over monic integer $f$ of odd degree at most
$d$, with $f'(0)=0$ and even part $\lambda x^2$,
$\lambda>0$. This is the smallest of our three classes.

\begin{corollary}\label{cor:permanent}
Suppose that for some fixed $0<\varepsilon<1$ and all
sufficiently large $d$,
\[
              H_{\rm q}(d)\le \exp\big(O((\log d)^{2-\varepsilon})\big).
\]
Then the permanent has no family of polynomial-size arithmetic
circuits over $\mathbb C$, even with arbitrary constants.
In particular $\mathrm{VP}_{\mathbb C}\ne\mathrm{VNP}_{\mathbb C}$.

More precisely, if the permanent has polynomial-size complex
arithmetic circuits, then for some $\gamma>0$ and all large $d$,
\[
            H_{\rm q}(d)>
               \exp\!\left(\gamma\left(\frac{\log d}{\log\log d}\right)^2\right).
\]
For every sufficiently large odd $d$, a field in this class of
degree exactly $d$ has more nested hyperbolic cycles than the
displayed bound.
\end{corollary}

Since $H_{\rm q}(d)\le H(d)$, an upper bound of the same form
on $H(d)$ would suffice. The proof in \S\ref{sec:perproof}
uses a polynomial in $n$ variables of degree $n$ that becomes
$P_n$ after a monomial substitution. The argument gives no circuit
lower bound from the cycle estimate with $\varepsilon=0$.

\medskip
\noindent\emph{Separate Lean proof of Theorem~\ref{thm:main}.}\enspace
\url{https://github.com/agerko1729/smale13}

\clearpage
\part{A short formula with many roots}
\section{A polynomial with many roots}\label{sec:scalar}

Two ingredients of this part come from Claude
\cite[\S2.5 and Appendices A--B]{claude}. One is the
decomposition of two crossing equalities in two directions
with complementary weights. The other is a recursive grouping
of a square grid. We supply a proof by matching parts, use
the grid on the digit tables of a specific polynomial and
count every occurrence of a factor. The following sign argument
is classical.

For $n\ge1$ put $D_n=2^n-1$ and
\begin{equation}\label{eq:pn}
               P_n(X)=\sum_{a=0}^{D_n}(-1)^a4^{-a^2}X^a .
\end{equation}
At $X=16^j$ the term indexed by $j$ determines the sign.
In fact, for $j=0,\ldots,D_n$,
\begin{equation}\label{eq:sign}
 (-1)^j4^{-j^2}P_n(16^j)
    =\sum_{a=0}^{D_n}(-1)^{a-j}4^{-(a-j)^2}\ge\tfrac12 .
\end{equation}
The term at $a=j$ is one. Moving away from it on either side
gives a finite alternating sum starting with $-1/4$, with
decreasing term magnitudes. Each such sum lies between $-1/4$
and zero, including the case of an empty sum. Thus each interval
$(16^j,16^{j+1})$, $0\le j<D_n$, contains a root. The $D_n$
intervals exhaust the degree, so each root is unique in its
interval and simple. See Figure~\ref{fig:roots}.

\begin{figure}[htbp]
\centering
\includegraphics[width=.97\linewidth]{gaussian.pdf}
\caption{The normalized function $4^{-s^2}P_3(16^s)$.
At $s=0,\ldots,7$ its signs alternate and its
absolute value is at least $1/2$.}
\label{fig:roots}
\end{figure}

Hardy \cite[\S3]{hardy} studied the corresponding partial theta
series. Petrovitch \cite[pp.~41--42]{petrovitch} explicitly treats
finite sums with coefficients $q^{a^2}$ for $0<q\le1/3$. Here
$q=1/4$ and the argument is $-X$. The absolute coefficients have
consecutive log-concavity ratios $16>4$, so the criteria of
Hutchinson and Kurtz apply \cite{hutchinson,kurtz}.
In arithmetic complexity, Garc\'ia-Marco, Koiran and Tavenas
\cite[Lemma 4]{gkt} consider
$g_{n,v}(X)=\sum_{a=0}^{D_n}2^{va(D_n-a)}X^a$.
We have $P_n(X)=g_{n,2}(-4^{-D_n}X)$.

\subsection{The cost of a formula}

The direct sum \eqref{eq:pn} has $2^n$ terms. To make its roots
give more cycles than any power of the degree, we need a much
shorter expression. We count every occurrence of every factor,
even when the same factor occurs elsewhere in the expression.

\begin{definition}[Formula and its cost]
Level zero consists of monomials $cX^a$, where $a$ is a
nonnegative integer. Constants and zero are allowed. At level
$i\ge1$ an expression has the form
\begin{equation}\label{eq:formula}
             \sum_{j=1}^{k_i} c_j \prod_{u=1}^{r_i} F_{ju}(X)
\end{equation}
with children $F_{ju}$ of level $i-1$. Unless specified otherwise,
the coefficients $c,c_j$ are real and may have either sign.
The positive integers $k_i,r_i$ are common to the entire level,
with sums padded by zeros and products by ones. For a formula of height $v$
set
\[
                 S=\prod_{i=1}^v k_i,\qquad R=\prod_{i=1}^v r_i .
\]
\end{definition}

Expanding the formula into a tree with no sharing gives at most
$SR$ monomial leaves. We keep the two costs separate because
realizing a product by flows costs more than realizing a sum.
Neither cost measures the number of bits in a coefficient.

Full expansion has at most $S^R$ monomials. Indeed a level
with arities $k_i,r_i$ changes an upper bound $M$ on the number
of terms to $k_i M^{r_i}$, starting at one. By Descartes' rule
a nonzero output thus has at most $S^R-1$ positive roots. The
gap between this upper bound and what short formulas can achieve
is large. A family with $2^n$ simple positive roots,
power-of-two product arities and $\log(SR)=O(n^{1-\delta})$ for
fixed $0<\delta<1$ and all large $n$ would already give
$\log H(d)=\Omega((\log d)^{1/(1-\delta)})$. To see this, take
$n$ of order $(\log d)^{1/(1-\delta)}$ with a small enough
constant in Theorem~\ref{lem:planar}. Control of $R$ matters
as well as that of $S$.

\begin{lemma}\label{lem:formula}
For all sufficiently large $n$, the polynomial \eqref{eq:pn} has a
formula \eqref{eq:formula} over $\Q$ with
\[
             \log S=O(n/\sqrt{\log n}),\qquad R\le n^{1/4}.
\]
Each $r_i$ is a power of two and every leaf exponent is less than $2^n$.
\end{lemma}

The difficulty is the square in $4^{-a^2}$. For example, splitting
$a$ into two blocks of digits still leaves a cross term involving
both blocks. We first express $a^2$ using short integers shared
between local tables. We sum products of table entries subject
to equality of the two copies of each shared integer.
Section~\ref{sec:rectangle} removes pairs of these equalities.
Section~\ref{sec:merge} iterates the reduction and counts the
resulting formula.

\subsection{Interpolating a square}

Assume $n\ge256$. Take the largest $g=2^{2^\ell}\le n^{1/4}$
with $\ell$ a nonnegative integer. Then $\ell\ge1$ and
\[
                         g^4\le n<g^8 .
\]
This choice permits $\ell$ successive square roots of $g$,
all even integers, ending at two.

\paragraph{Arranging the bits.}
Put $w=\lceil n/g^2\rceil$ and $b=2^w$. Pad the binary expansion
of $a$ with zeros in positions $n,\ldots,wg^2-1$. Divide it into
$g^2$ digits of $w$ bits each. Starting from the least significant
digit, put digit $p+gq$ in row $p$, column $q$ of a square array,
with $0\le p,q<g$. Denote this digit by $b_{pq}$. Define
\[
 h_p(Z)=\sum_{q=0}^{g-1} b_{pq}Z^q,\qquad
 h_*(Z)=\sum_{p=0}^{g-1} b^p h_p(Z),\qquad T=b^g .
\]
Since $b^p T^q=b^{p+gq}$, we have $h_*(T)=a$.

\paragraph{Replacing one large argument by small ones.}
We use evaluation and interpolation of digit polynomials as in
integer multiplication \cite{toom}. The degree of $h_*^2$ is at
most $2g-2$. Let $L_u$ be the Lagrange basis polynomial at node
$u$ for the nodes $0,\ldots,2g-1$. Interpolation gives
\begin{equation}\label{eq:square}
        a^2=\sum_{u=0}^{2g-1}L_u(T)h_*(u)^2,\qquad
        h_*(u)=\sum_{p=0}^{g-1} b^p h_p(u).
\end{equation}
Using $2g$ nodes lets us assign two to each of $g$ vertices below.
The weights are integers. Indeed, with $m=2g-1<T$,
\[
 L_u(T)=\prod_{\substack{0\le j\le m\\j\ne u}}\frac{T-j}{u-j}
       =(-1)^{m-u}\binom Tu\binom{T-u-1}{m-u}.
\]
As a small example of the interpolation alone, take $g=2$.
The two row polynomials are linear. Their values at $0,1,2,3$
are smaller than $4b$, yet suffice to recover $(h_0+bh_1)^2$
at $b^2$.

\paragraph{What the tables need to share.}
Summing the $g$ terms gives $0\le h_p(u)<b(2g)^g$.
Allow one extra digit in base $2g$ and use
\[
              \lambda_n=w+(g+1)\log_2(2g)
                       =O(n/g^2)
\]
bits, since $g^3\log(2g)=o(n)$. The width is an integer
because $\log_2(2g)=2^\ell+1$. For fixed $p$ the $2g$ values
determine the entire row polynomial $h_p$. For fixed $u$ the
$g$ values determine $h_*(u)$. Each row can therefore supply a
signed monomial and each node a scalar. Their product is
\begin{equation}\label{eq:contrib}
 \prod_{p=0}^{g-1}(-X)^{b^p h_p(T)}
 \prod_{u=0}^{2g-1}4^{-L_u(T)h_*(u)^2}
                         =(-1)^a4^{-a^2}X^a .
\end{equation}

\subsection{One table per vertex}

\begin{definition}[Labels and the value of a graph]
In a finite directed graph with loops and parallel edges, give each
edge $e$ a finite label set $\Lambda_e$. A source label $s_e$
and a target label $t_e$ range independently over $\Lambda_e$.
At vertex $i$ let $A_i$ be a table of polynomials in $\Q[X]$
indexed by the labels at all ends incident to $i$. Write
$[\mathcal E]$ for the indicator of a condition $\mathcal E$.
The value of the graph $\Gamma$ with these tables is
\[
               \operatorname{val}(\Gamma)
                  =\sum_{s,t}\prod_e [s_e=t_e]\prod_i A_i .
\]
Here $s,t$ are the full lists of source and target labels.
Even the two ends of a loop are separate table arguments.
\end{definition}

Let vertex $i$ serve as row $i$ and as both interpolation nodes
$i,i+g$. For each ordered pair $(p,i)$, including $p=i$, take two
edges from $p$ to $i$ for $h_p(i)$ and $h_p(i+g)$, respectively.
Use $\Lambda_e=\{0,\ldots,2^{\lambda_n}-1\}$ on every edge. This set
contains all the values that have to be transmitted.

At vertex $i$ construct $A_i$ by the following two rules.
\begin{enumerate}
\item Read the $2g$ outgoing labels in node order
$0,\ldots,2g-1$. They must be the values of a single polynomial
$h_i$ of degree less than $g$, with integer coefficients
$b_{iq}\in[0,b)$. In the $w$-bit digit $b_{iq}$ require bit $v$ to
vanish whenever $w(i+gq)+v\ge n$, counting bits from $v=0$.
If any test fails, set the entry to zero. Otherwise $h_i$ is
unique. Start the entry with $(-X)^{b^i h_i(T)}$.
\item For each node $u=i,i+g$ read its incoming labels $v_p$
from the $g$ rows. Form $z=\sum_p b^p v_p$ and multiply the
entry by $4^{-L_u(T)z^2}$.
\end{enumerate}
The padding test also covers a partially filled digit. Every
entry is a rational scalar times a monomial of degree less than
$2^n$. For this graph,
\begin{equation}\label{eq:graph}
                    P_n(X)=\operatorname{val}(\Gamma).
\end{equation}
Indeed each $n$-bit input determines every outgoing label, and
the edge equalities then determine every incoming label.
Conversely, every nonzero summand recovers exactly one input from
the valid rows. Both incoming sums at each vertex are then the
correct $h_*(u)$, so the summand is \eqref{eq:contrib}.

\subsection{Integer partitions as labels}

\begin{definition}[Weight]
For an integer $e\ge0$ let $\Partitions(e)$ consist of all
multisets of positive integers with sum $e$, and put
$p(e)=|\Partitions(e)|$. In particular $p(0)=1$.
An edge with label set $\Partitions(e)$ has weight $e$.
The total weight of a graph counts each edge once.
\end{definition}

A ${\lambda_n}$-bit string selects a subset of $\{2,\ldots,{\lambda_n}+1\}$.
Add ones to make the sum $({\lambda_n}+1)^2$. Removing the ones
recovers the string. Use this injection at both ends of each
edge and set table entries to zero off the image. The value
\eqref{eq:graph} is unchanged. The initial numbers $K_0$ of
vertices and $M_0$ of edges, and the total weight $E_0$, are
\begin{equation}\label{eq:initial}
 K_0=g,\qquad M_0=2g^2,\qquad
 E_0=M_0({\lambda_n}+1)^2=O(n^2/g^2).
\end{equation}
In particular $M_0E_0=O(n^2)$.

The injection alone gives no saving. It enlarges the set of
possible labels. The saving comes when we merge edges.
For $M$ edges of total weight $E$ the logarithm of the number
of assignments of one label per edge is at most $3\sqrt{ME}$
by the partition estimate in Section~\ref{sec:merge} and
Cauchy--Schwarz. Halving $M$ without increasing $E$ reduces
this bound by a factor of at least $\sqrt2$.

\section{Two ways to separate a pair of equalities}\label{sec:rectangle}

The two directions and the complementary weights in
Lemma~\ref{lem:rectangle} come from
\cite[Appendix B, Lemmas 9--10 and Theorem B]{claude}.
Here we need rational factors and an explicit count of their
indices for edges of possibly unequal weight. We derive these
by matching individual parts and reversing coefficients.

Place four labels at the corners of a rectangle as in
Figure~\ref{fig:rectangle}. The order is
$\left(\begin{smallmatrix}a&b\\ d&c\end{smallmatrix}\right)$.
The two diagonal edges have weights $e_0,e_1$, so
\[
    a,c\in\Partitions(e_0),\qquad b,d\in\Partitions(e_1),
    \qquad L=e_0+e_1 .
\]
Here $e_0,e_1$ are arbitrary nonnegative integers. We will replace
the two diagonal equalities by a sum. In each summand, grouping
by rows or grouping by columns will leave just one partition
shared between the groups.

\begin{lemma}\label{lem:rectangle}
There are rational-valued functions $F_s$ such that
\begin{equation}\label{eq:sep}
            [a=c][b=d]=\sum_{s=0}^{2L}F_s(a,b,c,d).
\end{equation}
For $v\ge0$ let $I_v=\{(e,i)\in\Z_{\ge0}^2:e+i\le v\}$.
Thus $|I_v|\le(v+1)^2$. For each $s$, put $s'=2L-s$.
The \emph{same} function admits both representations
\begin{align}
 F_s(a,b,c,d)
   &=\sum_{j\in I_s}\ \sum_{\pi\in\Partitions(s)}
           U^s_j(\pi,a,b)\, V^s_j(\pi,c,d), \label{eq:row}\\
   &=\sum_{j\in I_{s'}}\ \sum_{\pi\in\Partitions(s')}
           \widetilde U^s_j(\pi,a,d)\,\widetilde V^s_j(\pi,c,b).
           \label{eq:col}
\end{align}
All four families of factors take rational values.
\end{lemma}

\begin{figure}[htbp]
\centering
\includegraphics[width=\linewidth]{rectangle.pdf}
\caption{For fixed $s$, the line between the two groups denotes
the partition $\pi$ in \eqref{eq:row} or \eqref{eq:col}. If the
row weight is above $L$, the column weight is below $L$ by the
same amount.}
\label{fig:rectangle}
\end{figure}

The order of the choices matters. We can first choose $s$
on \emph{every} rectangle of a grid and then decide to use
\eqref{eq:row} throughout or \eqref{eq:col} throughout.
The total weight in at least one direction is at most
the sum of the original weights, even when different rectangles
favor different directions.

In \cite[Appendix B]{claude}, Claude composes operators on a space graded by partition weight
in two orders. Lemma~9 there allows the grade of the input
space to differ from the common weight of the two polynomials
defining the operators. Section~\ref{sec:merge} adapts the grid of
\cite[\S2.5 and Appendix A, Theorem A]{claude} by retaining
parallel edges with their individual weights and counting every
copy of a table entry. For earlier work on the two ways of
separating four indices see Hrube\v{s}, Wigderson and Yehudayoff
\cite[Lemma 3.5]{hwy}. Related decompositions of crossing
equalities are due to Khoruzhii \cite{khoruzhii} and
Pokutta \cite{pokutta}. We derive all the identities used below.

\subsection{Scalar orthogonality}

Write $[z^j]$ for extraction of a coefficient. For $k,q\ge1$ define
\[
 B_{kq}(t)=k(1-t)[z^{q-1}](1-z)^{k-1}(1-tz)^{-k-1}.
\]
This polynomial has integer coefficients, degree at most $q$
and $B_{kq}(1)=0$. The identity we need is
\begin{equation}\label{eq:orth}
        \sum_{k\ge1}\frac{t^k}{k}B_{kq}(t)B_{kr}(t)
                     =q\,t^q[q=r]\qquad(q,r\ge1).
\end{equation}
For $0<t<1$, this is Meixner orthogonality \cite{meixner} in
another normalization. The generating function and squared norms
in \cite[Eq.~18.23.4 and Table~18.19.1]{dlmf} give
$B_{kq}(t)=k(1-t)q\,t^{q-1}M_{q-1}(k-1;2,t)$ and \eqref{eq:orth}.

Here we need the identity in $\Q[[t]]$. For a direct proof
extract $[z^{q-1}w^{r-1}]$ from
\[
 (1-t)^2\sum_{k\ge1}kt^k
       \frac{((1-z)(1-w))^{k-1}}{((1-tz)(1-tw))^{k+1}}
               =\frac{t}{(1-tzw)^2}.
\]
Indeed, use $\sum_{k\ge1}kx^{k-1}=(1-x)^{-2}$ with
$x=t(1-z)(1-w)/((1-tz)(1-tw))$ and simplify using
\[
 (1-tz)(1-tw)-t(1-z)(1-w)=(1-t)(1-tzw).
\]
The factor $t^k$ ensures that only finitely many indices
contribute through any specified order in $t$.

\subsection{A polynomial obtained by matching parts}

\begin{proof}[Proof of Lemma~\ref{lem:rectangle}]
We construct one polynomial whose coefficients, after
normalization, are the $F_s$. Evaluation at one will give
\eqref{eq:sep}. A factorization of its coefficients will give
\eqref{eq:row}, and reversal will then give \eqref{eq:col}.

\paragraph{Weights of pairs.}
Distinguish all occurrences of each part, even equal parts at the
same corner. A perfect matching is a partition of these occurrences
into unordered pairs. Give a pair of values $p,q$ the polynomial
weight in the following table.
\[
\begin{array}{ll}
 \text{same corner}     & 0\\
 \text{opposite corners}& p\,t^p[p=q]\\
 \text{same column, different corners} & t^p B_{pq}(t)\\
 \text{same row, different corners}    & t^q B_{pq}(1/t)
\end{array}
\]
In the last two lines $p$ comes from $a$ or $c$ and $q$ from
$b$ or $d$. For each perfect matching multiply its pair weights.
Define $H_{abcd}(t)$ to be the sum of these products, with the
empty product equal to one. An odd number of occurrences gives
the zero polynomial.

Each weight has degree at most $p+q$. Interchanging $b,d$
replaces each weight $W(t)$ by $t^{p+q}W(1/t)$, because it
exchanges row and column pairs and preserves the nonzero
diagonal weights. In a perfect matching the sum of $p+q$
over the pairs equals $2L$. Hence
\begin{equation}\label{eq:reverse}
      \deg H_{abcd}\le2L,\qquad H_{adcb}(t)=t^{2L}H_{abcd}(1/t).
\end{equation}

\paragraph{Recovering the two equalities.}
At $t=1$ the row and column weights vanish because $B_{pq}(1)=0$.
Only matches of equal parts on the two diagonals survive.
Write $m_k(\pi)$ for the multiplicity of $k$ in a partition $\pi$ and
\[
                 u(\pi)=\prod_{k\ge1}k^{m_k(\pi)}m_k(\pi)! .
\]
When $a=c$, the bijections between the parts of size $k$ in $a$
and $c$ number $m_k(a)!$, and their pairs contribute
$k^{m_k(a)}$. Counting the other diagonal in the same way gives
\[
         H_{abcd}(1)=u(a)u(b)[a=c][b=d].
\]
Thus \eqref{eq:sep} holds for
$F_s(a,b,c,d)=[t^s]H_{abcd}(t)/(u(a)u(b))$.

For example, if all four labels are $(1)$, the three matchings
contribute $t^2$, $t^2(1-t)^2$ and $(t-1)^2$.
The resulting coefficients $1,-2,3,-2,1$ sum to one.
Cancellations can be large. For $a=c=(2,1)$ and $b=d=(1,1)$,
the $F_s$ in order are
\[
               4,\ -16,\ 32,\ -30,\ 0,\ 21,\ 0,\ -30,\ 32,\ -16,\ 4 .
\]
They sum to one and their absolute values sum to $185$.
The formula \eqref{eq:formula} allows coefficients of either sign.

\paragraph{Separating the two rows.}
For an occurrence $x$ define a polynomial $f_k(x)$ by
\[
 f_k(x)=
 \begin{cases}
   k[p=k],   & x\text{ has value }p\text{ in }a\text{ or }c,\\
   B_{kq}(t),& x\text{ has value }q\text{ in }b\text{ or }d .
 \end{cases}
\]
For any pair $x,y$ joining the two rows its weight equals
\[
                    \sum_{k\ge1}\frac{t^k}{k}f_k(x)f_k(y).
\]
For the diagonal $b,d$ this is \eqref{eq:orth}. On the other
diagonal and in either column at most one term is nonzero, giving
the required weight. This expansion takes place in $\Q[[t]]$.
We used $t=1$ only in the finite matching polynomial.

Choose one index $k$ for each pair joining the rows. Write
$\sigma$ for the multiset of these indices and $e$ for its sum.
For fixed $\sigma$ we can compute a polynomial for each row
separately. For the top row, take any partial matching within
the row and any assignment of indices $k_x$ to its unmatched
occurrences $x$ with multiset of values $\sigma$. Multiply the
weights of its matched pairs and all the $f_{k_x}(x)$ on the
unmatched occurrences. Let $C_\sigma(a,b;t)$ be the sum of
these products over all partial matchings and assignments.
Construct $C_\sigma(c,d;t)$ by the same rule for the bottom row.

To join the two partial matchings, pair the occurrences carrying
each index $k$ by an arbitrary bijection. This gives
$m_k(\sigma)!$ choices and contributes $(t^k/k)^{m_k(\sigma)}$
in addition to the factors already included in the row
polynomials. Conversely, cutting the pairs between the rows
recovers the partial matchings, assignments and bijections
uniquely. Therefore in $\Q[[t]]$,
\[
 H_{abcd}(t)=\sum_{e\ge0}t^e\sum_{\sigma\in\Partitions(e)}
     v(\sigma)\,C_\sigma(a,b;t)C_\sigma(c,d;t),
 \qquad
 v(\sigma)=\prod_{k\ge1}\frac{m_k(\sigma)!}{k^{m_k(\sigma)}} .
\]

\paragraph{Factors for a single coefficient.}
At order $s$ only $e\le s$ contributes. Fix $j=(e,i)\in I_s$.
For $\pi\in\Partitions(s)$ set both factors to zero if $\pi$
has fewer than $s-e$ ones. Otherwise remove $s-e$ ones to
obtain $\sigma\in\Partitions(e)$ and set
\[
 \begin{aligned}
 U^s_j(\pi,a,b)
     &=\frac{v(\sigma)}{u(a)u(b)}[t^i]C_\sigma(a,b;t),\\
 V^s_j(\pi,c,d)
     &=[t^{s-e-i}]C_\sigma(c,d;t).
 \end{aligned}
\]
For fixed $e$ the map adding $s-e$ ones to $\sigma$ is injective.
Its images for different $e$ can overlap. For instance, if
$s\ge3$, both $(2)$ and $(2,1)$ can produce a $2$ and $s-2$
ones. Recording $e$ in $j$ makes the inverse unambiguous.
Summing over $\pi$ and $j$ extracts exactly the coefficient
defining $F_s$, hence proves \eqref{eq:row}. All these sums are
finite.

By \eqref{eq:reverse}, for $s'=2L-s$,
\[
      F_s(a,b,c,d)=\frac{u(d)}{u(b)}F_{s'}(a,d,c,b).
\]
Thus \eqref{eq:col} follows on taking, for $j\in I_{s'}$,
\[
 \widetilde U^s_j(\pi,a,d)=u(d)U^{s'}_j(\pi,a,d),\qquad
 \widetilde V^s_j(\pi,c,b)=V^{s'}_j(\pi,c,b)/u(b).
\]
\end{proof}

\section{Reducing the grid and counting the operations}\label{sec:merge}

Suppose a graph as in \eqref{eq:graph} has $K=q^2$ vertices
and $\nu$ directed edges for each ordered pair of vertices,
including loops. Assume that $q$ and $\nu$ are positive and
even. Each edge has a partition label set of some weight.
Write $M=\nu K^2$ for the number of edges and $E$ for their
total weight.

\begin{lemma}\label{lem:merge}
The value of this graph is a sum of at most $(2E+2)^{3M/2}$ graph
values. Each new graph has $q$ vertices, $\nu q^2/2$ directed edges
per ordered pair, $M/2$ edges in total and total weight at most $E$.
Its vertices represent disjoint blocks of $q$ old vertices.
Each new table entry is a sum of at most
$\exp(6\sqrt{ME/q})$ rational multiples of products, each product
using one entry from every old vertex in the corresponding block.
\end{lemma}

\begin{proof}
We count two sums separately. The outer sum chooses a new
graph. The inner sums give a formula for each entry of its
tables in terms of the old tables.

\paragraph{Pairing all edges.}
Arrange the vertices in a $q$ by $q$ grid. Number the $\nu$
parallel edges at each ordered pair by the same list of
$\nu/2$ channel pairs, with tags 0 and 1 in each pair.
For each channel pair and all ordered indices $i,j,k,l$ take
the two edges
\[
 \begin{aligned}
       (i,j)&\longrightarrow(k,l) &&\text{with tag 0},\\
       (i,l)&\longrightarrow(k,j) &&\text{with tag 1}.
 \end{aligned}
\]
Every tag-0 edge specifies $i,j,k,l$. Exchanging $j,l$ is a
bijection on the endpoint indices, so every tag-1 edge is also
used once. We have $M/2$ pairs. Denote their source labels by
$a,b$ and their respective target labels by $c,d$ as in
Figure~\ref{fig:grid}. Coincident corners pose no problem
because different edge ends have separate labels.

\begin{figure}[htbp]
\centering
\includegraphics[width=\linewidth]{grid.pdf}
\caption{One pair of directed edges in a $4$ by $4$ grid. Merging the
rows gives an edge from $i$ to $k$. Merging the columns gives
an edge from $j$ to $l$. The same choice of direction is made
for all pairs in a summand.}
\label{fig:grid}
\end{figure}

\paragraph{Choosing the graph.}
For each pair $\rho$ write $L_\rho$ for the sum of its two
weights. Apply \eqref{eq:sep} and expand the product over
pairs. Fix a tuple $(s_\rho)_\rho$ in this expansion. The
two candidate totals for the next graph satisfy
\[
          \sum_\rho s_\rho + \sum_\rho (2L_\rho-s_\rho)
                      = 2\sum_\rho L_\rho=2E.
\]
Use rows for every pair if the first total is at most $E$,
and columns for every pair otherwise. Expand the sums over
the auxiliary indices in the chosen representation. Leave
each $\pi$ to serve as the label on a new edge.
For each pair there were at most $2E+1$ choices of $s_\rho$
and then at most $(2E+1)^2$ of the auxiliary index.
This gives the asserted bound on the number of new graphs.

\paragraph{Assigning the factors.}
Write $s=s_\rho$ and $\alpha$ for the auxiliary index at the
pair shown in Figure~\ref{fig:grid}. In the row direction,
$U^s_\alpha(\pi,a,b)$ goes to row $i$, which contains both
sources. The factor $V^s_\alpha(\pi,c,d)$ goes to row $k$,
which contains both targets. In the column direction,
$\widetilde U^s_\alpha(\pi,a,d)$ goes to column $j$ and
$\widetilde V^s_\alpha(\pi,c,b)$ to column $l$.
In each case both old arguments of a factor are at vertices
of the block receiving it. The only shared argument is $\pi$.
Use a separate copy of $\pi$ at each new edge end and impose
equality of the copies as in \eqref{eq:graph}.

For each ordered pair $i,k$ of new row vertices, the old
indices $j,l$ take $q^2$ values in each channel pair.
For columns the free indices are $i,k$. Thus the new edge
multiplicity is $\nu q^2/2$, again even. The total number of
edges is $M/2$, one for each pair. The choice of direction
bounds their total weight by $E$.

\paragraph{Forming an entry.}
At a merged vertex fix the new end labels. Sum over all old
end labels there, multiplying the $q$ old table entries by
all the assigned factors. All old edge equalities have already
been replaced. Thus each old end label occurs only in its
own block and these separate sums reproduce the graph value
by distributivity. This also applies when both ends of a new
edge belong to one block.

Each old vertex had $\nu K$ incoming and $\nu K$ outgoing
labels. A block of $q$ vertices therefore has $2q\nu K=2M/q$
old end labels. We use the global bound $2E$ on their total weight because
the set of all old ends counts each edge twice.

For weight $e>0$ set $t=1/\sqrt e$. The generating function
for partitions gives
\[
 \begin{aligned}
 p(e)\exp(-te)&\le\prod_{j\ge1}(1-\exp(-tj))^{-1},\\
 \log\prod_{j\ge1}(1-\exp(-tj))^{-1}
   &=\sum_{k\ge1}\frac1{k(\exp(tk)-1)}
     \le\frac{\zeta(2)}t\le\frac2t .
 \end{aligned}
\]
Here $\exp(tk)-1\ge tk$ and $\sum_{k\ge1}k^{-2}\le2$.
Thus $\log p(e)\le3\sqrt e$, also for $e=0$.
If the weights of the old ends in the block are $e_j$,
the logarithm of the number of assignments is at most
\[
             3\sum_j\sqrt{e_j}
                 \le 3\sqrt{(2M/q)(2E)}=6\sqrt{ME/q}.
\]
Each assignment gives one of the products in the lemma.
\end{proof}

\subsection{Counting every copy of a table entry}

\begin{proof}[Proof of Lemma~\ref{lem:formula}]
Start with \eqref{eq:initial}, where the multiplicity is two.
After $i$ merges, $0\le i\le\ell$, the parameters on every
branch satisfy
\[
       K_i=2^{2^{\ell-i}},\qquad M_i=2^{-i}M_0,\qquad E_i\le E_0.
\]
Indeed the side length for the next merge is $q=K_{i+1}$
and the multiplicity stays even. The parameter $E_i$ can
depend on the branch. At $i=\ell$ there are two vertices.

\paragraph{From the final graph back to the leaves.}
Take one label for every edge of the final graph and use it
at both ends. The partition bound and Cauchy--Schwarz give
at most $\exp(3\sqrt{M_\ell E_0})$ such assignments.
For each, multiply the two selected table entries. All choices
of graphs along the branch and all final assignments go into
the outermost sum, at level $\ell+1$. Thus
\[
 k_{\ell+1}\le \exp(3\sqrt{M_\ell E_0})
      \prod_{i=0}^{\ell-1}(2E_0+2)^{3M_i/2},
 \qquad r_{\ell+1}=2 .
\]
Now expand each occurrence of an entry at level $i+1$
separately, as in Lemma~\ref{lem:merge}. For $0\le i<\ell$,
\[
             k_{i+1}\le\exp(6\sqrt{M_iE_0/K_{i+1}}),
             \qquad r_{i+1}=K_{i+1}.
\]
At each level one can pad to the largest sum length used.
This integer is bounded by the displayed real upper bound.
From the root down, the product arities are
$2,K_\ell,K_{\ell-1},\ldots,K_1$. The leaves are entries of the
original graph, with exponents less than $2^n$.
Figure~\ref{fig:tree} shows an example.

\begin{figure}[htbp]
\centering
\includegraphics[width=\linewidth]{tree.pdf}
\caption{The formula for $\ell=2$ and $g=16$.
One summand is shown at each sum, and only one of its
children is expanded further. The three product arities
are $2$, $K_2=2$ and $K_1=4$, giving $R=16$.}
\label{fig:tree}
\end{figure}

\paragraph{Total cost.}
All product arities are powers of two. Since $K_{i+1}^2=K_i$
and $K_\ell=2$,
\[
           R=2\prod_{i=0}^{\ell-1} K_{i+1}
            =K_\ell\prod_{i=0}^{\ell-1}\frac{K_i}{K_{i+1}}
            =g\le n^{1/4}.
\]
Adding the logarithms of the bounds on $k_i$ gives
\begin{equation}\label{eq:sumcost}
 \log S\le A_n:=
 \tfrac32\log(2E_0+2)\sum_{i<\ell} M_i
        +3\sqrt{M_\ell E_0}
        +6\sum_{i<\ell}\sqrt{\frac{M_i E_0}{K_{i+1}}}.
\end{equation}
Both sums start at $i=0$. The first term is
$O(g^2\log n)=O(n^{1/2}\log n)$.
The last sum, without the factor six, is
$\sqrt{M_\ell E_0}\,\xi_\ell$, where
\[
                \xi_\ell=\sum_{j=1}^{\ell}2^{(j-2^{j-1})/2}
\]
by the substitution $j=\ell-i$. This sequence is bounded
since the ratio of successive summands tends to zero.
Finally $2^\ell=\log_2 g\asymp\log n$ and $M_0E_0=O(n^2)$.
Hence $\sqrt{M_\ell E_0}=O(n/\sqrt{\log n})$.
\end{proof}

\paragraph{Scale of the estimate.}
For comparison, summing the $2^n$ monomials directly costs
$\log S=n\log 2$. For $\ell=11,12,13$, respectively, the ratios
$A_n/(n\log 2)$ round to $1.331,\ 0.941,\ 0.666$.
The range for $\ell=12$ starts at $n=2^{16384}$.
These figures describe the explicit upper bound in
\eqref{eq:sumcost}. They give no lower bound on the size of
a formula or on the first $n$ for which a saving is possible.

To check the scale uniformly for $g^4\le n<g^8$, put
$c_\ell=(6+12\xi_\ell)/(2^{\ell/2}\log 2)$. For $\ell\ge11$,
\[
 c_\ell \le \frac{A_n}{n\log 2}
 \le c_\ell\!\left(1+\frac{4\log_2 g}{g}\right)
                 +\frac{96\log_2 g}{g^2}.
\]
Indeed, the last two terms of \eqref{eq:sumcost}, divided by
$n\log 2$, give $c_\ell g^2({\lambda_n}+1)/n$. The definition of
${\lambda_n}$ puts this last multiplier between $1$ and
$1+4(\log_2 g)/g$. Also $\sum_{i<\ell}M_i<4g^2$ and
$2E_0+2<g^{16}$ in this range. The first six terms of
$\xi_\ell$ sum to between $2.9793259$ and $2.9793260$.
The tail is less than twice its first term, hence less than
$6\cdot10^{-9}$. In particular $A_n<0.95 n\log 2$ for
$\ell\ge12$. Including $\log R=\log g$ in the comparison
with the direct leaf count preserves the saving.

\subsection{A consequence for sparse products}\label{sec:tau}

The two dynamical constructions use the full depth of
Lemma~\ref{lem:formula}. A separate question requires a shallow
formula. Koiran \cite[Conjecture 3]{koiran} asks whether a
nonzero univariate polynomial
\[
 F(X)=\sum_{a=1}^k\prod_{j=1}^r P_{aj}(X),\qquad
 P_{aj}\in\R[X],\qquad |\supp P_{aj}|\le t ,
\]
has at most polynomially many distinct real roots in terms of
$krt$. This is the real $\tau$-conjecture
\cite{hrubes,kpt}. There is no charge for the lengths of the
coefficients or the magnitudes of the exponents.

\begin{corollary}\label{cor:tau}
For every sufficiently large $n$ there are integer factors as
above giving $2^n-1$ distinct simple positive roots, with
\[
 \sqrt{\log n}<r\le\log n,\qquad
 \log t=O(n/r),\qquad
 \log k=O\!\left(n\sqrt{\frac{\log\log n}{\log n}}\right).
\]
In particular the number of such roots exceeds every polynomial
bound in $krt$.
\end{corollary}

\begin{proof}
Stop at the first $i$ with $K_i\le\log n$ and set $r=K_i$.
For large $n$, $K_0>\log n$ and $K_\ell=2$. Since
$K_{i-1}=r^2$, we have $r>\sqrt{\log n}$. Also
$2^i=\log g/\log r$.

Each remaining vertex groups $g/r$ original vertices. Expand a
table entry at it as a polynomial. Each nonzero term before
collecting powers of $X$ uses one monomial from each original
vertex in the group. Such a monomial takes its exponent from
the $wg$ bit positions of its digit row, and the rows use
disjoint sets of positions. Hence each exponent in the entry
is specified by a subset of at most $wg^2/r$ positions, each
used at most once. We may take $t=2^{wg^2/r}$, which gives
$\log t=O(n/r)$.

Sum over the choices of graphs and all edge labels at stage $i$.
This gives $F=P_n$ with rational factors, one per remaining vertex.
Only the choices in this outer sum contribute to $k$. Thus
\[
 \log k \le
   \tfrac32\log(2E_0+2)\sum_{j<i}M_j+3\sqrt{M_i E_0}
   =O\!\left(n^{1/2}\log n+n\sqrt{\frac{\log r}{\log g}}\right).
\]
This gives the asserted bound and $krt=2^{o(n)}$.

Multiply each factor by the same positive common multiple of all
coefficient denominators. This multiplies $P_n$ by a constant,
leaving its roots unchanged. By \eqref{eq:sign} there is a root
in each of $D_n$ disjoint positive intervals. Since the degree
is $D_n$, all these roots are simple.
\end{proof}

\paragraph{Which growth bounds remain possible.}
Put $s=krt$. Expanding the products and using Descartes' rule
on both half-lines gives at most $2kt^r-1$ distinct real roots,
including a possible zero at the origin. Here $P_n$ itself
has $2^n$ nonzero terms, so $2^n\le kt^r\le s^r$.
Consequently $n\log 2\le(\log n)\log s$, which implies
$\log n=O(\log\log s)$. Thus on this family the number of
roots, though superpolynomial in $s$, is at most
$\exp(O(\log s\,\log\log s))$.

Koiran \cite[Theorem~7 and discussion after Conjecture~3]{koiran}
shows that a real-root bound $2^{(\log s)^{1+c}}$ for some
$0<c<1$ would exclude the permanent from $\mathrm{VP}^0$.
This class allows only $0,\pm1$ as input constants and bounds
both size and formal degree by polynomials. By
Corollary~\ref{cor:allroots}, a bound of this form on $H(d)$
implies such a root bound, with a slightly larger $c<1$.
Corollary~\ref{cor:permanent} gives a stronger circuit lower
bound from a weaker hypothesis on cycles.

Likewise $H(d)\le2^{d^{o(1)}}$ would give a root bound
$2^{s^{o(1)}}$, since $1920ktr^3+3\le1923s^3$. Koiran
\cite[Proposition~2]{koiran} derives from this root bound a
lower bound against polynomial-size depth-four circuits for the
permanent with integer constants of polynomial bit length.
The circuit lower bound now holds unconditionally in characteristic
zero with arbitrary constants by Limaye, Srinivasan and Tavenas
\cite[J. ACM version, Corollary~4]{lst}. Their iterated matrix product entry
is a projection of the permanent. In its layered path graph,
add an edge of weight one from sink to source and unit loops
at internal vertices. A cycle cover picks a path and loops
at the unused vertices. For $n\times n$ matrices and
$\lfloor\sqrt{\log n}\rfloor$ factors the lower bound at fixed
depth is superpolynomial in $n$ and the graph has polynomially
many vertices.

Neither of Koiran's two weaker real-root bounds is refuted here.
Smale's Problem~4 \cite{smale} concerns \emph{integer} roots
and the length of a straight-line program starting from $1,X$.
For its implications in algebraic complexity see Shub and
Smale \cite{shub} and B\"urgisser \cite[Theorem~1.1]{burgisser}.

Tavenas \cite[Conjecture~3.23]{tavenas} asks for a polynomial
bound in $kt2^r$. This also fails since $2^r\le n^{\log 2}$
and $\log(kt)=o(n)$.

The factors can have signed coefficients, outside the
nonnegative-factor setting of \cite{gkt}. They are chosen jointly by
the graph construction. For fixed nonempty factor supports
and independent standard Gaussian coefficients, Briquel and
B\"urgisser \cite[Theorem 1.1]{briquel} bound the expected
number of distinct real roots by $O(kr^2t)$ in our notation.

\paragraph{Size of the integer coefficients.}
For a scalar multiple of $P_n$ with integer coefficients,
the constant coefficient must be divisible by $4^{D_n^2}$
because the leading coefficient of $P_n$ has absolute value
$4^{-D_n^2}$. The smallest positive multiplier is $4^{D_n^2}$,
of binary length $2D_n^2+1$. If the absolute values of the
integer coefficients of all factors are bounded by $Y$, then
the constant coefficient of their sum of products is bounded
by $kY^r$. Thus in any such representation of a nonzero
multiple of $P_n$,
\[
                  \log_2 Y\ge (2D_n^2-\log_2 k)/r .
\]
For the parameters of the corollary, at least one factor
coefficient therefore requires $2^{(2-o(1))n}$ bits.

We can also choose the common multiplier in the proof so that
every factor coefficient has at most $2^{(2+o(1))n}$ bits.
Here are the details. For one surviving table entry its
group contains $K_j/r$ vertices of stage
$j$ for each $j<i$. They have $2M_j/r$ end labels of total
weight at most $2E_0$. By the counting argument of
Lemma~\ref{lem:merge}, the number of terms in the full expansion
of this entry is at most
\[
        \exp\!\left(6\sum_{j<i}\sqrt{M_j E_0/r}\right)
                    =\exp(O(n/\sqrt r))=2^{o(n)} .
\]
The bound follows by summing a geometric series, using $M_j=2^{-j}M_0$
and $M_0E_0=O(n^2)$. There are only $kr=2^{o(n)}$ entries
in the outer sum, counted with repetition.

Each term has a scalar of the form $4^\omega a'/b'$, where $\omega$
is an integer, $b'>0$, and $a',b'$ are integers of polynomial
bit length in $n$. To check the latter assertion, put
$W=2E_0+2=n^{O(1)}$. The part sizes and indices contributing
to \eqref{eq:row} and \eqref{eq:col} are at most $W$.
By the binomial expansion, coefficients of $B_{kq}$ with
$k,q\le W$ are bounded in magnitude by $2^{O(W)}$.
Each row polynomial is a sum over at most $W^{O(W)}$ partial
matchings and assignments, each involving at most $W$
polynomials of degree at most $2W$. Its coefficients are
therefore at most $2^{O(W^2+W\log W)}$ in magnitude.
The factorials and powers in $u(\pi)$ and $v(\sigma)$ use
$O(W\log W)$ bits. A term uses at most $\sum_{j<i}M_j$
such rational factors, one for each new edge end in its group.

In particular, for an absolute $C_1$ we may choose the fraction
in each expanded term to satisfy
\[
 \log_2(2+|a'|)+\log_2(2+b')
 \le C_1\Big(1+\sum_{j<i}M_j\Big)(W^2+W\log W)=n^{O(1)} .
\]

The power of four comes from at most $2g$ interpolation nodes.
In the original tables $|L_u(T)|\le T^{2g-1}$ and
$|z|\le gb^{g-1}2^{\lambda_n}$, even before imposing equalities.
Put $\omega_*=\max|\omega|$ and $B_*=\prod b'$ over all expanded
terms of all entries, counting each occurrence. We obtain
\[
 \begin{aligned}
 \omega_* &\le 2g\,T^{2g-1}(gb^{g-1}2^{\lambda_n})^2
                 \le 2^{2n+o(n)},\\
 \log_2 B_*&=\sum_{\rm terms}\log_2 b'
       \le kr\,\exp(O(n/\sqrt r))\,n^{O(1)}=2^{o(n)} .
 \end{aligned}
\]
The first estimate uses $wg^2=n+O(g^2)$ and
$wg+\lambda_n=o(n)$. Multiply every factor by
$4^{\omega_*}B_*$. Its expanded terms now have integer coefficients
$4^{\omega_*+\omega}a'(B_*/b')$. The base-two logarithm of
their absolute values, for nonzero terms, is at most
$4\omega_*+n^{O(1)}+\log_2 B_*$. Collecting equal powers
adds at most the logarithm of the number of terms to this bound.
This proves the claimed upper bound on bit length.

Koiran \cite[Definition~8 and discussion after Conjecture~3]{koiran}
also suggests a real-root bound polynomial in $s_*+\log e_*$ for
nonzero members of $\mathrm{SPS}_{s_*,e_*}$. This class consists
of integer polynomials representable as sums of products satisfying
the following conditions.
\begin{enumerate}
\item Across all occurrences of factors, the total number of
nonzero monomials is at most $s_*$.
\item Each factor coefficient is a difference of two nonnegative
integers each with at most $s_*$ ones in binary.
\item Each factor has degree at most $e_*$, and each coefficient
has absolute value at most $2^{e_*}$.
\end{enumerate}
For a cleared term, the integer $|a'|(B_*/b')$ has $2^{o(n)}$
bits. Multiplication by $4^{\omega_*+\omega}$ shifts the digits
without adding any ones. At each exponent, add the positive and
negative magnitudes separately. Binary carries cannot increase
the number of ones. Since there are only $2^{o(n)}$ terms,
each resulting magnitude has at most $2^{o(n)}$ ones.
The total number of factor monomials is at most $krt$ and their
degrees are below $2^n$. Thus we can take $s_*=2^{o(n)}$ and
$e_*=2^{3n}$ for all large $n$. The $2^n-1$ roots also refute
this proposed bound.

The integer-root question is unaffected. In fact the only rational
root of $P_n$ is $4^{D_n}$. By positivity and the rational root test
for $4^{D_n^2}P_n$, the candidates are $2^h$ with $h$ a nonnegative
integer. The terms of $P_n(2^h)$ are signed powers of two with
exponents $ha-2a^2$. By strict concavity the minimum is unique
unless $h=2D_n$. A unique minimum leaves an odd sum after division
by that power of two. At $h=2D_n$ the terms at $a$ and $D_n-a$ cancel.

\newpage

\subsection{Why an upper bound would separate circuit classes}\label{sec:perproof}

We prove Corollary~\ref{cor:permanent} using the transfer results
of Parts~II and III. Their proofs do not use this subsection.

An arithmetic circuit uses variables and scalar constants and
computes with addition, subtraction and multiplication. It can
reuse intermediate values. Over a field $\mathbb K$,
$\mathrm{VP}_{\mathbb K}$ consists of polynomial families whose
degrees, variable counts and circuit sizes are polynomially bounded
in the family index. In $\mathrm{VNP}_{\mathbb K}$ we allow a sum
of such a family over all Boolean assignments to polynomially
many auxiliary variables. The permanent of an $n\times n$ matrix
$A$ is $\sum_\pi\prod_i A_{i,\pi(i)}$, summed over permutations.
It is complete for $\mathrm{VNP}_{\mathbb K}$ in characteristic
zero \cite[Theorem~2]{valiant}.

\begin{proof}[Proof of Corollary~\ref{cor:permanent}]
Suppose the permanent has polynomial-size circuits over $\mathbb C$.
On real inputs we can store the real and imaginary parts at each
gate separately. This gives polynomial-size circuits over $\R$ for
the permanent. We adapt the binary encoding of Garc\'ia-Marco,
Koiran and Tavenas \cite[Lemma~4, Theorem~6(ii), (9)--(10)]{gkt}.
With indices $0\le i,j<n$, set
\[
 Q_n(W)=\sum_{b\in\{0,1\}^n}
   \prod_i\big(1-b_i+b_i\,4^{-4^i}W_i\big)
   \prod_{i<j}\big(1+(4^{-2^{i+j+1}}-1)b_ib_j\big).
\]
Writing $a=\sum_i2^i b_i$, we have
$a^2=\sum_i4^i b_i+\sum_{i<j}2^{i+j+1}b_ib_j$ on Boolean inputs.
Thus the summand is $4^{-a^2}\prod_i W_i^{b_i}$.
The substitution $W_i=(-X)^{2^i}$ gives $P_n(X)$.

Before summation, the displayed product in $W,b$ has a formula
of size and degree $O(n^2)$. The model allows the very small
real constants in its factors. Hence $(Q_n)$ belongs to
$\mathrm{VNP}_{\R}$. By completeness it has polynomial-size
real circuits under our supposition.

The degree of $Q_n$ is only $n$. Reduce the circuit to depth
four \emph{before} making the substitution. Tavenas
\cite[Theorem~1]{depth} gives a sum of products of sums of monomials
of size $n^{O(\sqrt n)}$. Both product layers have arity
$O(\sqrt n)$. After substitution, each bottom product is a
monomial of degree at most $O(\sqrt n)\,2^n$. A sum just above it
has at most $n^{O(\sqrt n)}$ terms, as does the top sum.
Padding the upper product arity to a power of two gives
\[
       \log S=O(\sqrt n\log n),\qquad R=O(\sqrt n).
\]
The leaf exponents use $O(n)$ bits.

Theorem~\ref{lem:planar} alone now gives $2^n-1$ cycles for
general fields in degree $\exp(O(\sqrt n\log n))$. For the
more restrictive claim, take $h=\lceil\sqrt n\rceil$ in
Proposition~\ref{prop:lienard-transfer}, using the actual bit
bound in place of $n$ there. The improved estimate gives
$\log(m+J)=O(\sqrt n\log n)$. Thus for some $A\ge1$ and all large
$n$, the sufficient threshold for odd degrees, $C_A(m+J)^{76}+3$,
is at most $\exp(A\sqrt n\log n)$.

Given $d$, put $v=\log d$ and
$n=\lfloor(v/(4A\log v))^2\rfloor$. For large $d$ we have
$\log n\le2\log v$ and $A\sqrt n\log n\le v/2$. The threshold
is therefore at most $\sqrt d$. Take the largest odd degree at
most $d$ in Proposition~\ref{prop:lienard-transfer}. It gives
$2^n-1$ nested hyperbolic cycles, and for all large $d$
\[
       \log(2^n-1)>(n-1)\log 2\ge
              \frac{\log 2}{32A^2}\left(\frac{v}{\log v}\right)^2.
\]
This proves the conditional lower bound. Since
$v^{2-\varepsilon}=o((v/\log v)^2)$, it also proves the first
implication.
\end{proof}

\clearpage
\part{Planar polynomial fields}
\section{Realization on an annulus}\label{sec:planar}

We prove Theorem~\ref{lem:planar}. In the scalar coordinate $s=\log X$
the target function is $F(e^s)$. We first construct a composition
near the identity whose first nonzero displacement coefficient is
this function. We then realize an approximation to that composition
as the first return of a planar polynomial field. The number of
scalar motions controls the degree of the field, even when a
monomial at a leaf of the formula has a very large exponent.

For Pugh's scalar problem, Lins Neto \cite[\S3]{linsneto}
obtained arbitrarily many isolated closed solutions by perturbing
a quadratic equation with a cubic term whose coefficient changes sign.
With a strictly positive cubic coefficient there are at most three
closed solutions \cite[Theorem~2]{linsneto}. For periodic
coefficients Gasull \cite[Theorem~4.2]{gasull} attributes this
bound to Pliss.

Smale \cite[Problem~13, p.~16 of the second version]{smale}
sketches McMullen's approach via the Lie algebra of polynomial
vector fields on the line. This suggests using brackets to prescribe
a displacement. For our degree estimate we must count the motions
used at each multiplication.

For other constructions of a single nest see \cite{dmt,cen,lundberg,sextic}.
In \cite[\S\S4--6]{sextic} a local passage generates a large power,
and the passage maps are composed to obtain a first return.
Here we arrange the passages according to an arithmetic formula.

\subsection{Calculus of scalar motions}

\begin{definition}
An \emph{ideal motion} is the time-$\lambda u^p$ map of
$\dot s=e^{\xi s}$, with $\xi,\lambda\in\R$ and an integer $p\ge1$.
The parameter $u$ is common to all motions in a composition.
A composition $U_u$ \emph{represents $f$ at order $p$} if
\[
               U_u(s)=s+u^p f(s)+O(u^{p+1}).
\]
Its length is the number of ideal motions, counting every occurrence.
The empty composition is the identity and represents zero at every
positive integer order.
\end{definition}

For small $|u|$ every motion, its inverse and any fixed finite
composition are defined near any given compact interval of inputs.
Indeed at $u=0$ all maps are the identity. They are jointly analytic
in $s,u$ there by analytic dependence of the flow. The remainder estimate
thus holds on the interval in $C^k$ in $s$ for each fixed $k$.
The size of the neighborhood of $u=0$ can depend on the interval
and the composition.

\begin{lemma}\label{lem:motions}
Suppose $U_u,V_u$ represent $f,g$ at orders $p,q$ and have
lengths $\ell_U,\ell_V$.
\begin{enumerate}
\item $U_u^{-1}$ represents $-f$ at order $p$. Any real multiple
of $f$ can be represented at that order with length at most $\ell_U$.
\item If $p=q$, then $V_u\circ U_u$ represents $f+g$ at
order $p$ and has length $\ell_U+\ell_V$.
\item The composition $V_u^{-1}\circ U_u^{-1}\circ V_u\circ U_u$
represents the Lie bracket $[f,g]=fg'-gf'$ at order $p+q$ and
has length $2(\ell_U+\ell_V)$.
\end{enumerate}
\end{lemma}

\begin{proof}
Reversing the list and negating the times gives the inverse.
The identity $U_u\circ U_u^{-1}=\mathrm{Id}$ gives its coefficient
$-f$. For a factor $c\ne0$ replace $u$ by $|c|^{1/p}u$ and
invert if $c<0$. For the sum both displacements start at order
$p$. Evaluating the second at the output of the first changes
it only at order $2p$ or higher.

Write $U_u=\mathrm{Id}+v$ and $V_u=\mathrm{Id}+w$, suppressing
$u$ in the displacements. Then
\[
\begin{aligned}
 (V_u\circ U_u-U_u\circ V_u)(s)
 &= w(s+v(s))-w(s)-v(s+w(s))+v(s)\\
 &= w'(s)v(s)-v'(s)w(s)+O(u^{q+2p})+O(u^{p+2q})\\
 &= u^{p+q}[f,g](s)+O(u^{p+q+1}).
\end{aligned}
\]
Here $v''=O(u^p)$ and $w''=O(u^q)$ on a slightly larger interval.
Apply $(U_u\circ V_u)^{-1}$ to the two outputs. Its derivative
is $1+O(u)$, so their leading difference is unchanged. The second
output becomes $s$, which proves the commutator formula.
\end{proof}

\subsection{Multiplication by two brackets}

For each subexpression $G$ of \eqref{eq:formula} we represent
$e^{\xi s}G(e^s)$ for any prescribed shift $\xi\in\R$, with a
length bound independent of $\xi$. At a leaf $cX^a$ use the
time-$cu$ map of $\dot s=e^{(a+\xi)s}$. For a binary product
let $f,g$ be the two unshifted functions and put
$\xi_-=(\xi-1)/2$, $\xi_+=(\xi+1)/2$. Then
\begin{equation}\label{eq:product}
  \tfrac12\big([e^{\xi_-s}f,e^{\xi_+s}g]
             -[e^{\xi_+s}f,e^{\xi_-s}g]\big)=e^{\xi s}fg .
\end{equation}
After division by $e^{\xi s}$ the two brackets are $[f,g]+fg$
and $[f,g]-fg$. Their difference eliminates both derivatives.
By Lemma~\ref{lem:motions}, the two brackets together cost at
most eight times the larger of the two length bounds. Subtraction
and division by two need no further motions.

At level $i$ of the formula each $r_i$-fold product is a
balanced binary tree of depth $\log_2 r_i$. Its length bound
therefore increases by a factor at most $8^{\log_2 r_i}=r_i^3$.
All terms at this level have the same order $\prod_{j\le i}r_j$,
so each sum costs a further factor $k_i$. At the root of the tree
take shift zero. The resulting $U_u$ has length at most $SR^3$
and represents $F(e^s)$ at some positive integer order $p$.

Choose disjoint closed intervals about the logarithms of the $N$
designated roots. Make them small enough that on each one $F(e^s)$
has opposite endpoint signs and its derivative stays away from
zero. Fix a compact interval $I$ containing all of them in its
interior. The normalized displacement $(U_u-\mathrm{Id})/u^p$
converges to $F(e^s)$ in $C^1(I)$. Fix $u>0$ small enough to
retain the endpoint signs and the derivative bounds. There is now
a tolerance $\eta>0$ such that every map within $\eta$ of $U_u$
in $C^1(I)$ has a simple fixed point in each of the $N$ intervals.

The four remaining approximations are made in the order
\[
        A\to\infty,\qquad \eps\downarrow0,\qquad
        \alpha\uparrow1,\qquad \rho_0\downarrow0 .
\]
At each step we fix a finite parameter value that changes the
complete map on $I$ by less than $\eta/4$ in $C^1$. The compact
intervals used for intermediate motions can be much larger than $I$.

\subsection{Three rational motions per ideal motion}

Consider the time-$\tau$ map of $\dot s=e^{\xi s}$, with the time
now fixed and possibly negative. For $\xi=0$ it is just a translation.
For $\xi\ne0$ the coordinate
\[
          \chi(s)=\frac{1-e^{-\xi s}}{\xi}
\]
has unit velocity. The map is $\chi^{-1}(\chi(s)+\tau)$, and its
domain is exactly
\[
                         e^{-\xi s}-\xi\tau>0 .
\]
Indeed $e^{-\xi s}$ changes linearly in time and must stay positive
up to the endpoint. On any compact subinterval of this domain we
approximate the map using only time-one flows of ratios of affine
functions.

Let $G_A$ be the time-one map of
\[
              \dot s=\frac{2A}{\xi}\frac{A-\xi s}{1+A-\xi s},
              \qquad A>0 .
\]
The coordinate $v=A-\xi s$ satisfies $\dot v=-2Av/(1+v)$.
On $v>0$ we have $\dd(v+\log v)/\dd t=-2A$. Since
$v+\log v$ maps $(0,\infty)$ bijectively onto $\R$, the
flow exists in both time directions there. Starting at
$v_0=A-\xi s>0$ we obtain at time one
\[
            v_1=A-\xi G_A(s),\qquad v_1 e^{v_1}=v_0 e^{v_0-2A}.
\]
On any fixed compact $s$-interval this gives $v_1=O(Ae^{-A})$
as $A\to\infty$. Differentiating the identity gives
\[
 \frac{e^A}{A}G_A'(s)=e^{-\xi s}\frac{1+A-\xi s}{A}
                       \frac{e^{-v_1}}{1+v_1}
                 \longrightarrow e^{-\xi s}.
\]
The convergence is uniform. Hence
$\chi_A(s)=(G_A(s)-G_A(0))e^A/A$ converges to $\chi$ in $C^1$
on compact intervals.

Use $G_A$, translate by $\tau Ae^{-A}$, then run the velocity
of $G_A$ with its sign reversed. After the translation the
$v$-coordinate is $v_1-\xi\tau Ae^{-A}$. Dividing this by
$Ae^{-A}$ gives
\[
          (1-\xi s/A)e^{-\xi s-v_1}-\xi\tau
               \longrightarrow e^{-\xi s}-\xi\tau .
\]
The right side has a positive minimum on the chosen compact input
interval. Thus the inverse motion also takes place in $v>0$
for large $A$, away from the pole at $-1$. The three maps give
\[
  G_A^{-1}\big(G_A(s)+\tau Ae^{-A}\big)
     = \chi_A^{-1}\big(\chi_A(s)+\tau\big)
     \longrightarrow \chi^{-1}\big(\chi(s)+\tau\big)
\]
in $C^1$. To see this, enclose all ideal outputs in the interior
of a compact interval on which $\chi'$ has a positive lower bound.
Uniform convergence keeps the translated arguments inside the
corresponding $\chi_A$-image. The inverse derivatives converge
by the reciprocal derivative formula.

Apply this construction on slightly enlarged intervals around the
successive ideal inputs from $I$. By induction the perturbed outputs
stay in the next input interval, and the chain rule gives $C^1(I)$
convergence of the composition. Since the list is finite, one
sufficiently large $A$ works for all motions. Fix it. The resulting
number of rational motions of duration one is $N_\circ\le3SR^3$.

\subsection{Executing the motions in one turn}

First remove the poles, since the different velocities will be
evaluated along a common trajectory. For the $j$-th affine ratio
$a_j(s)/b_j(s)$ use
\[
           g_j(s)=\frac{n_j(s)}{d_j(s)},\qquad
           n_j=a_jb_j,\qquad d_j=b_j^2+\eps^2 .
\]
Each rational motion stays away from its own poles on the compact
set of trajectories under consideration. In a neighborhood of this
set $g_j$ and its first derivative converge uniformly to the original
velocity and derivative. Continuous dependence for the state and
its initial-value derivative gives $C^1$ convergence of the
time-one maps, hence of their composition on $I$. Fix a sufficiently
small $\eps>0$. All $g_j$ are now smooth on $\R$ with at most
linear growth.

We use the angle $\theta$ as time. Choose centers
$0<\theta_1<\cdots<\theta_{N_\circ}<2\pi$, one for each motion
in order of application. In this subsection sums run from $1$ to
$N_\circ$. For $0<\alpha<1$ put
\begin{equation}\label{eq:pulse}
     \frac{\dd s}{\dd\theta}=\sum_j p_j(\theta)g_j(s),
 \qquad p_j(\theta)=\frac{1-\alpha^2}
       {2\pi(1-2\alpha\cos(\theta-\theta_j)+\alpha^2)} .
\end{equation}
These Poisson kernels have integral one over the turn. For example,
their Fourier series are
$(1+2\sum_{l\ge1}\alpha^l\cos(l(\theta-\theta_j)))/(2\pi)$.
Choose disjoint closed intervals $I_j\subset(0,2\pi)$ with
$\theta_j$ in their interiors, as in Figure~\ref{fig:schedule}.
The denominator of $p_j$ is bounded away from zero off $I_j$
as $\alpha\uparrow1$. Thus $w_j=\int_{I_j} p_j\,\dd\theta\to1$.
Set $\widehat p_j=p_j/w_j$ on $I_j$ and zero elsewhere.

\begin{figure}[htbp]
\centering
\includegraphics[width=.98\linewidth]{schedule.pdf}
\caption{The pulses $p_j$ in \eqref{eq:pulse} for $\alpha=0.85$
and centers $\pi/3,\pi,5\pi/3$, in units of their common peak
height. The shaded intervals $I_j$ have half-width $\pi/6$.
Restricting each pulse to its own interval and restoring its
integral to one makes the three motions run in sequence.}
\label{fig:schedule}
\end{figure}

Replacing $p_j$ by $\widehat p_j$ in \eqref{eq:pulse} executes
the composition exactly. During $I_j$ the sole velocity is
$g_j$ in the time variable $\int_{\min I_j}^{\theta}\widehat p_j(v)\,\dd v$,
which goes from zero to one. Between the intervals the state is
constant. For the uncut pulses the total error in the weights is
\[
          e_\alpha=\sum_j\|p_j-\widehat p_j\|_{L^1[0,2\pi]}
                   =2\sum_j(1-w_j)\longrightarrow0 .
\]

To control the resulting error in the return map, let $s,\widehat s$
denote the two solutions starting at the same $s_0\in I$.
For either choice of pulses the sum of their integrals is $N_\circ$.
Thus linear growth and Gronwall's inequality put both solutions
in a fixed compact interval, uniformly in $\alpha,s_0$. Take a common bound $B$ on $|g_j|,|g_j'|,|g_j''|$ there for all $j$. Subtract the
two integral equations and apply Gronwall's inequality with Lipschitz
coefficient $B\sum_j p_j(\theta)$ to get
\[
           \|s-\widehat s\|_\infty\le B e_\alpha e^{B N_\circ}.
\]
For $v=\partial s/\partial s_0$ the variational equation gives
\[
        \log v(\theta)=\int_0^\theta\sum_j p_j(t)g_j'(s(t))\,\dd t .
\]
The analogous identity holds for $\widehat v$. Both logarithms
are bounded in absolute value by $B N_\circ$. Their difference is
bounded by $B e_\alpha + B N_\circ\|s-\widehat s\|_\infty$.
This proves $C^1(I)$ convergence of the one-turn map even though
the peak heights of the pulses diverge. Fix $\alpha<1$ sufficiently
close to one.

\subsection{Clearing the denominators}

On the unit circle $\cos(\theta-\theta_j)=x\cos\theta_j+y\sin\theta_j$.
We use this linear expression also on a thin surrounding annulus.
With $\rho_0>0$ put
\[
 \begin{aligned}
    q_0 &= x^2+y^2, & s &= (q_0-1)/\rho_0,\\
    e_j &= 1-2\alpha(x\cos\theta_j+y\sin\theta_j)+\alpha^2,
        & c_j &= e_j d_j(s),\\
    C &= \prod_j c_j, &
    P &=\frac{1-\alpha^2}{2\pi}\sum_j n_j(s)\prod_{i\ne j} c_i .
 \end{aligned}
\]
Here $P/C$ is the sum in \eqref{eq:pulse} after replacing each cosine
of an angle difference by the corresponding linear expression. Define the autonomous polynomial field
\begin{equation}\label{eq:annulus}
      (\dot x,\dot y)=2 q_0 C(x,y)\,(-y,x)+\rho_0 P(x,y)\,(x,y).
\end{equation}
Since $s$ has degree two in $x,y$, the degrees of $n_j(s)$ and
$d_j(s)$ are at most four and that of $c_j$ is at most five.
The tangential term has degree at most $5N_\circ+3$ and the
radial term at most $5N_\circ$. Thus the field has degree at most
$15SR^3+3$.

Fix a compact interval $I'$ containing the trajectories of
\eqref{eq:pulse} from $I$ in its interior. On the cylinder with
$s\in I'$ write
\[
            (x,y)=\sqrt{1+\rho_0 s}\,(\cos\theta,\sin\theta).
\]
For sufficiently small $\rho_0$ one has $q_0>0$. Each $e_j$ converges
uniformly, with its $s$-derivative, to the angular factor
$1-2\alpha\cos(\theta-\theta_j)+\alpha^2\ge(1-\alpha)^2$.
Also $d_j\ge\eps^2$, so $C>0$ on the corresponding annulus.
Directly from \eqref{eq:annulus},
\[
       \dot\theta=\frac{x\dot y-y\dot x}{q_0}=2q_0 C,\qquad
       \dot s=\frac{2(x\dot x+y\dot y)}{\rho_0}=2q_0 P .
\]
The factor $q_0$ in the tangential term makes the cancellation
exact, giving $\dd s/\dd\theta=P/C$. This right side and its
$s$-derivative converge uniformly on the cylinder to those of
\eqref{eq:pulse}. The limiting trajectories have a positive margin
from the radial boundary. Continuous dependence up to the first exit
therefore keeps the perturbed trajectories in the annulus for a full
turn. Applying the variational equation again gives $C^1(I)$
convergence of the one-turn map. Fix $\rho_0>0$ sufficiently small.
The four errors together are less than $\eta$, so the $N$ simple
fixed points persist.

\subsection{Isolation, nesting and degree}

The angular speed has a positive minimum on the compact annulus.
One turn takes finite physical time and gives the first return
to the initial ray. Its derivative is positive by the scalar
variational equation. At a simple fixed point it differs from one,
so the periodic orbit is hyperbolic. In one of the two time
directions the return contracts a small interval around that point.
Flowing its interior gives an open neighborhood of the orbit, by
transversality. All trajectories meeting this neighborhood approach
the orbit in that time direction. This excludes every other periodic
orbit.

By scalar uniqueness, the radial graphs of the selected orbits
stay strictly ordered at every angle. For a graph of radius
$r_*(\theta)$ the map $(r,\theta)\mapsto(r/r_*(\theta),\theta)$,
extended by fixing the origin, is a homeomorphism of the plane
taking the graph to the unit circle. Indeed $r_*$ is continuous
and bounded above and away from zero. Thus the bounded component
of the complement extends from the origin up to the graph on each
ray. These components are strictly nested.

If the actual degree $d_0$ is less than the prescribed $d$, multiply
both components by $(x+a)^{d-d_0}$, choosing $a$ so that $x+a$ is
positive on the annulus. This creates a line of equilibria at
$x=-a$ outside the annulus. On the annulus it only changes the
speed and preserves the first return. Finally rotate the coordinates
by a generic angle. The pair of degree-$d$ homogeneous parts is
nonzero, so its projections onto both new axes are nonzero for such
a rotation. Both component degrees are now $d$, and the rotation
preserves the order of the radial graphs. This proves
Theorem~\ref{lem:planar}. \qed

Taking $F=P_n$ gives $2^n-1$ cycles. By Lemma~\ref{lem:formula},
$\log(15SR^3+3)=O(n/\sqrt{\log n})$. Section~\ref{sec:scale}
now proves Theorem~\ref{thm:main}(1).
\clearpage
\part{Classical Li\'enard systems}
\section{Compositions of increasing scalar maps}\label{sec:words}

In the classical Li\'enard system \eqref{eq:model} the independent
angular schedule of Section~\ref{sec:planar} is no longer available.
We use an excursion from the vertical axis to a turning point and
back on each side of the axis. On either upper branch the ordinate
increases as one traverses the branch from the turning point to
the axis. Thus only motions that increase the ordinate can be
executed in that direction. The oscillation will come from the
\emph{difference} of the two compositions. Here we construct
the compositions. Section~\ref{sec:classical} realizes them and
joins the lower branches.

\begin{definition}
A \emph{profile} $Q$ is a nonnegative real polynomial of positive
even degree and positive leading coefficient. For $c>0$ define
the elementary map $\Psi_{c,Q}$ on $(0,\infty)$ by
\begin{equation}\label{eq:elementary}
   \frac{\dd Z}{\dd v}=\frac{c}{Z+Q(v)},\qquad
   Z(-\infty)=z,\qquad \Psi_{c,Q}(z)=Z(+\infty).
\end{equation}
A \emph{word} $W$ is a finite list of elementary maps, applied in
the order listed. Write $|W|$ for its length and $W(z)$ for its
output. The empty word gives the identity. Concatenation $UV$
therefore gives $V\circ U$ as a map. For the substitution operator
$\mathcal T_W\varphi=\varphi\circ W$ the order is
\[
       \mathcal T_{UV}\varphi
          =\mathcal T_U\mathcal T_V\varphi=\varphi\circ V\circ U .
\]
\end{definition}

Each nonempty word is strictly increasing and takes $z$ to a value
greater than $z$, as we verify below. We will need a bound on both
its length and the degrees of its profiles.

\begin{lemma}\label{lem:words}
Let a formula of type \eqref{eq:formula}, with each $r_i$ a power
of two and each leaf exponent less than $2^n$, give a nonzero
polynomial $F$ with $N$ distinct simple positive roots. For every
integer $h\ge1$ there are two words $A_+,A_-$ such that $A_+-A_-$
has at least $N$ distinct simple positive zeros. Their lengths are
at most $J$ and their profile degrees at most $m$, where $J\ge1$
and $m\ge2$ are integers satisfying
\begin{equation}\label{eq:word-bounds}
  \log J\le\log S+O(Rh),\qquad
  \log m=O\bigl(n/h+h\log(2h)\bigr).
\end{equation}
The explicit choices in Proposition~\ref{prop:lienard-transfer}
also give $\log J\le\log S+O(h+\log(2R)\log(2Rh))$.
The implied constants are absolute.
\end{lemma}

The parameter $h$ sets the number of coprime moduli we use to
encode a leaf exponent. More moduli reduce the term $n/h$ at
the expense of longer words. For the formula of
Lemma~\ref{lem:formula} we choose $h=\lceil\sqrt n\rceil$.
Then $Rh=O(n^{3/4})$ and $\log m=O(\sqrt n\log n)$, both
$o(n/\sqrt{\log n})$. Thus the new costs preserve the saving
in $\log S$.

\subsection{Differences of elementary maps}

To make sense of the endpoints in \eqref{eq:elementary}, set
$v=\tan\theta$. With $q=\deg Q$, the new equation is
\[
  \frac{\dd Z}{\dd\theta}
   =\frac{c\cos^{q-2}\theta}
          {Z\cos^q\theta+\cos^q\theta\,Q(\tan\theta)} .
\]
The denominator is analytic up to both ends of
$[-\pi/2,\pi/2]$, where it equals the leading coefficient
of $Q$. For $Z\ge z>0$ it has a positive lower bound, obtained
by setting $Z=z$. The solution starting at $z$ therefore
exists throughout the interval, increases in the interior,
and has a finite final value. Uniqueness preserves strict order
in the initial values.

Now take $c=u\lambda$, with $\lambda>0$. At $u=0$ the solution
is constant. If the coefficients of $Q$ of fixed degree $q$
vary analytically with $u$ and $Q$ is a profile at $u=0$, the
denominator remains positive near each such constant solution
for small $|u|$. Analytic dependence gives a Taylor expansion
in $u$ of the final value. For a fixed finite composition the
expansion holds on each compact interval of positive inputs in
$C^k$ in $z$ for every fixed $k$.

\begin{definition}
Consider words $U,V$ of fixed lengths depending on $u>0$, whose
maps extend jointly analytically near $u=0,\ z>0$ and are the
identity at $u=0$. The pair $(U,V)$ \emph{represents $f$ at
order $p$}, a positive integer, if
\[
                       U(z)-V(z)=u^p f(z)+O(u^{p+1}).
\]
The length of the pair is $\max\{|U|,|V|\}$.
\end{definition}

For even $q$ and odd $1\le j<q$, take $Q_0(v)=v^q$ and
$Q_u(v)=v^q+u v^{j-1}$. Both are profiles for $u\ge0$.
Only $u>0$ gives the elementary maps used in our words.
For either solution the first variation at $u=0$ is
\[
                 \lambda\int_{-\infty}^v\frac{\dd w}{z+w^q}.
\]
In the coefficient of $u^2$ the contributions from this variation
therefore cancel on subtraction. The extra term $u v^{j-1}$ in
the second denominator gives
\begin{align}
 \Psi_{u\lambda,Q_0}(z)-\Psi_{u\lambda,Q_u}(z)
   &= u^2\lambda\int_{\R}\frac{v^{j-1}}{(z+v^q)^2}\,\dd v+O(u^3)
       \notag\\
   &= u^2\lambda I_{q,j} z^{-2+j/q}+O(u^3),
      \label{eq:elementary-power}
\end{align}
where $I_{q,j}>0$ is the integral at $z=1$. The expansion is
justified on the compact $\theta$-interval, and the second equality
uses $v=z^{1/q}w$. Choose $\lambda=1/I_{q,j}$.

To scale a coefficient at order $p$ by $a\ne0$, replace $u$ by
$|a|^{1/p}u$ in both words and interchange them if $a<0$.
Identical words represent zero. To add two coefficients of the
same order, concatenate the two first words and the two second
words. Indeed, if the pairs are $(U,V)$ and $(A,B)$, then
\[
     A\circ U-B\circ V=(A-B)\circ U+(B\circ U-B\circ V).
\]
Since $U=\mathrm{Id}+O(u)$ and $B'=1+O(u)$, the two coefficients
add. The resulting length is at most the sum of the pair lengths.

\subsection{Lie brackets without inverse maps}

The commutator of Section~\ref{sec:planar} uses inverse maps.
Here we first rearrange two lists of forward maps so that their
difference vanishes through the desired order. Changing one
block in each list then produces the bracket.

\begin{lemma}\label{lem:word-bracket}
Suppose $(U,V)$ represents $f$ at order $p$ and $(A,B)$ represents
$g$ at order $s$, with $p\ge s\ge1$. A pair of length at most
\[
   2^{s+1}\bigl(\max\{|U|,|V|\}+\max\{|A|,|B|\}\bigr)
\]
represents $[f,g]=fg'-gf'$ at order $p+s$.
\end{lemma}

The factor $2^{s+1}$ is exponential in the smaller order and
leads to the $O(Rh)$ cost in \eqref{eq:word-bounds}.
If $p<s$, exchange the two pairs and then reverse the sign by
interchanging the two output words.

\begin{proof}
In operator identities write $W$ for $\mathcal T_W$. Orders in $u$
refer to Taylor coefficients acting on smooth functions of $z$.
At each finite order these are differential operators, by Taylor
expansion of $\varphi(W(z))$ at $z$. In particular,
\[
      U-V=u^p f\partial_z+O(u^{p+1}),\qquad
      A-B=u^s g\partial_z+O(u^{s+1}).
\]
All four operators equal $\mathrm{Id}+O(u)$.

Start with the two blocks $P_0^+=UB$ and $P_0^-=VB$. Use the
Prouhet--Thue--Morse recursion \cite{allouche}
\[
        P_{i+1}^+=P_i^+P_i^-,\qquad P_{i+1}^-=P_i^-P_i^+ .
\]
Writing $\Delta_i=P_i^+-P_i^-$, we have
\[
   \Delta_{i+1}
     =\Delta_i(P_i^--\mathrm{Id})-(P_i^--\mathrm{Id})\Delta_i .
\]
Since $\Delta_0=O(u^p)$ and $P_i^--\mathrm{Id}=O(u)$, this gives
$\Delta_i=O(u^{p+i})$. In particular, $\Delta_{s+1}$ vanishes
through order $p+s$.

Write $P_{s+1}^+=UBX$, $P_{s+1}^-=VBY$ for the two suffixes
$X,Y$. Then
\[
          \Delta_{s+1}=(U-V)BX+VB(X-Y).
\]
Because $VB=\mathrm{Id}+O(u)$, comparison of coefficients through
order $p$ gives $X-Y=-u^p f\partial_z+O(u^{p+1})$.
Replace only the first displayed $B$ of each word by $A$. The
exact operator difference becomes
\[
          UAX-VAY=\Delta_{s+1}+(U-V)(A-B)X+V(A-B)(X-Y).
\]
Its first possible coefficient, at order $p+s$, is
$(f\partial_z)(g\partial_z)-(g\partial_z)(f\partial_z)$.
Applying it to the coordinate function $z$ gives $fg'-gf'$.
Each resulting word has $2^{s+1}$ blocks, each containing one
of $U,V$ followed by one of $A,B$, which proves the length bound.

For example, at $s=1$ the two unmodified words are
\[
        P_2^+=UB\,VB\,VB\,UB,\qquad P_2^-=VB\,UB\,UB\,VB.
\]
The bracket is obtained from $UA\,VB\,VB\,UB$ and
$VA\,UB\,UB\,VB$, read from left to right.
\end{proof}

\begin{remark}\label{rem:precision}
A higher-order term in this construction can have a large
coefficient. For example, in \eqref{eq:elementary-power} take
$(q,j)=(4,1)$ for $(U,V)$ and $(4,3)$ for $(A,B)$, always with
$\lambda=1/I_{q,j}$. Here $p=s=2$, $f=z^{-7/4}$, $g=z^{-5/4}$
and $[f,g](1)=1/2$. Both initial blocks have first-order
displacement $w=(16/3)z^{-3/4}$. Indeed, with
$C_4=\int_{\R}(1+v^4)^{-1}\,\dd v$, integration by parts gives
$I_{4,1}=3C_4/4$ and $I_{4,3}=C_4/4$. For the latter, substitute
$v\mapsto1/v$ on each half-line and integrate
$(v/(1+v^4))'$ to get $4\int_{\R}v^4/(1+v^4)^2\,\dd v=C_4$.

The first-order displacement in $P_i^-$ is $2^i w$. The recursion
for $\Delta_i$ therefore gives for the difference of the
\emph{unmodified} maps at $z=1$
\[
       P_3^+(1)-P_3^-(1)
          =8u^5[[[f,w],w],w](1)+O(u^6)
          =\frac{45056}{3}u^5+O(u^6).
\]
This is just one term in the difference of the modified words,
whose desired leading term is $u^4/2$. Even for short words,
the order alone can be a poor guide to choosing $u$ numerically.
We take $u$ small only after the entire pair has been constructed.
\end{remark}

\paragraph{A shorter way to obtain the same bracket.}
The loss $2^{s+1}$ comes from doubling the lists at each cancellation.
For one bracket we only need agreement through order $p+s$.
Since $U-V$ already vanishes to order $p$, it suffices to match
sums of powers of the \emph{positions} of the blocks. This
improvement will matter for Corollary~\ref{cor:permanent}.

\begin{lemma}\label{lem:moments}
In Lemma~\ref{lem:word-bracket} one may replace $2^{s+1}$ by
\[
  b_s=\min\{2^{s+1},\,4(s+1)^2\lceil\log_2(2s+2)\rceil\}.
\]
\end{lemma}

\begin{proof}
We first find two distinct binary lists $\alpha,\gamma$ of the same
length $l$ with $\alpha_0=1$, $\gamma_0=0$ and
\begin{equation}\label{eq:moments}
    \sum_{j=0}^{l-1}(\alpha_j-\gamma_j)j^i=0
                    \qquad(0\le i\le s).
\end{equation}
For $i=0$ use weight one. The positions of the ones, after
removing shared positions, solve the Prouhet--Tarry--Escott
problem, as in the doubling construction
\cite[\S5.1, Theorem~6]{allouche}. Equivalently
$\sum_j(\alpha_j-\gamma_j)X^j$ vanishes to order at least $s+1$
at one. We use the count of Bloch and P\'olya \cite{bloch},
discussed also in \cite[\S1]{moss}.

Set $a=\lceil\log_2(2s+2)\rceil$ and $b_s^*=4(s+1)^2a$.
Among lists of length $b_s^*$ the number of possible vectors of sums
is bounded by
\[
   \prod_{i=0}^s (1+(b_s^*)^{i+1})\le
                     2^{s+1}(b_s^*)^{(s+1)(s+2)/2}<2^{b_s^*}.
\]
Indeed $\log_2 b_s^*\le3a$. Two lists therefore have the same sums.
Deleting their common prefix and renumbering preserves
\eqref{eq:moments} by the binomial theorem. Exchange them if needed.
For example, for $s=2$ one can put the ones at $0,4,5$ in one
list and at $1,2,6$ in the other.

Use the substitution operators of the preceding proof. Write
$H=VB-\mathrm{Id}=O(u)$ and $D=(U-V)B=O(u^p)$. The list $\alpha$
specifies a word of $l$ blocks whose operator is
\[
       \prod_{j=0}^{l-1}(\mathrm{Id}+H+\alpha_j D),
\]
with smaller $j$ on the left. Its first block is $UB$, while
the list $\gamma$ starts with $VB$. Expand the difference of
the two products without commuting $H$ and $D$.
The terms without $D$ cancel. The coefficient of $H^i D H^k$ is
\[
      \sum_{j=0}^{l-1}(\alpha_j-\gamma_j)
                    \binom ji\binom{l-1-j}{k}.
\]
For $i+k\le s$ this vanishes by \eqref{eq:moments}, since the
binomial product is a polynomial in $j$ of degree at most $i+k$.
Larger $i+k$ give order greater than $p+s$.

Any term with two or more copies of $D$ also has order greater
than $p+s$, with one possible exception. When $p=s$, the term
$D^2$ has order at least $2p$. Its coefficient in either product
is $\binom w2$, where $w$ is the number of ones. The two counts
agree by \eqref{eq:moments} at $i=0$.

Thus the unmodified difference is $O(u^{p+s+1})$. Writing the two
words as $UBX,VBY$, the suffix calculation in the proof of
Lemma~\ref{lem:word-bracket} now applies unchanged. Replacing the
first $B$ by $A$ gives the bracket with at most $b_s^*$ blocks.
Taking the shorter of the two constructions proves the lemma.
\end{proof}

The count gives existence. It gives no polynomial running time
for finding the two lists. The total length still involves the costs
at successive product levels.

\subsection{Encoding large exponents}

\begin{proof}[Proof of Lemma~\ref{lem:words}]
Write $Y_e(z)=z^{1+e}$ for $e\in\R$. Equation~\eqref{eq:elementary-power}
represents $Y_{-3+j/q}$ at order two with one map in each word.
Only positive $u$ will be used, keeping the perturbed profiles
nonnegative. Since
\[
                    [Y_e,Y_{e'}]=(e'-e)Y_{e+e'},
\]
we can add indices by bracketing whenever they differ. We first
represent a common translate and rescaling of each leaf exponent
$a$. We will also need two neighboring translates to multiply
functions as in \eqref{eq:product}.

Set $K_h=2(h!)$, $B_h=2^{\lceil n/h\rceil}$ and
\[
     p_i=K_h(B_h+i)+1\quad(1\le i\le h),\qquad
     {\Pi_h}=\prod_{i=1}^h p_i>B_h^h\ge 2^n .
\]
These are odd pairwise coprime moduli. Indeed a common prime
divisor of $p_i,p_{i'}$ for $i\ne i'$ divides $K_h(i-i')$.
Every prime divisor of $|i-i'|$ divides $h!$, so the common
prime divides $K_h$, contradicting $p_i\equiv1\bmod K_h$.
Primality of the moduli themselves is unnecessary.

For $0\le a<2^n$, choose $0\le a_i<p_i$ by
$a_i({\Pi_h}/p_i)\equiv a\bmod p_i$. Then $\sum_i a_i({\Pi_h}/p_i)$
is congruent to $a$ modulo every $p_i$, hence modulo ${\Pi_h}$.
Dividing by ${\Pi_h}$ gives
\[
          \sum_{i=1}^h \frac{a_i}{p_i}=\frac a{\Pi_h}+\omega,
                       \qquad 0\le\omega<h,\quad \omega\in\Z .
\]
We must remove the carry $\omega$ while using only odd numerators
and even denominators and keeping the number of fractions fixed.

For $\nu\in\{-1,0,1\}$ start with the $h$ fractions
$(2a_i+1)/(2p_i)$. Add $h+2$ pairs of equal fractions, initially
$1/4$. In $h+1-\omega+\nu$ pairs replace both entries by $3/4$.
This number lies between $0$ and $h+2$. Each replacement raises
the sum by one. Subtract three from each of the resulting
$L_h=3h+4$ fractions. Their indices now sum to
\[
       \beta+\nu+a/{\Pi_h},\qquad
       \beta=-3L_h+\sum_{i=1}^h\frac1{2p_i}+\frac{h+2}{2}+h+1 .
\]
In particular $\beta$ is independent of $a$.

For example, let $n=4$, $h=2$ and $a=3$. Then $K_h=B_h=4$,
$(p_1,p_2)=(21,25)$, ${\Pi_h}=525$, and $(a_1,a_2)=(6,18)$ since
\[
                  \frac6{21}+\frac{18}{25}
                       =\frac{528}{525}=1+\frac3{525}.
\]
For shift zero use $13/42$, $37/50$, two pairs of $3/4$ and
two pairs of $1/4$. The ten indices sum to
$-25+1/42+1/50+3/525$. Changing one pair gives either neighboring
shift without changing the order of the representation.

Bracket first an index with denominator $2p_i$ and one with
denominator four. The two fractions differ since $p_i$ is odd.
Then bracket the result with each remaining index in turn.
Single indices lie in $(-3,-2)$, and every sum of at least two
is less than $-4$. Hence all bracket coefficients are nonzero
and can be divided out. With $s=2$ in Lemma~\ref{lem:word-bracket},
adding a single index to a pair of length at most $\ell\ge1$
costs at most $8(\ell+1)\le16\ell$. We have represented
$Y_{\beta+\nu+a/{\Pi_h}}$ at order $2L_h$ and length at most $16^{L_h}$.

\medskip
\noindent\emph{Multiplication and the total cost.}
Balance each $r_i$-fold product as in Section~\ref{sec:planar}.
There are $\log_2 R$ binary product levels on every path.
After $j$ such levels, write $R_j=2^j$. For each partial
expression $G$ we represent, at order $2R_j L_h$, each of
\[
          z^{1+R_j\beta+\nu}G(z^{1/{\Pi_h}}),\qquad \nu=-1,0,1 .
\]
At $j=0$ this follows from the leaf construction, including
scalar multiplication. Sums preserve the order. For the product
of two children with unshifted functions $f,g$, use
\begin{equation}\label{eq:word-product}
 [z^i f,z^k g]-[z^k f,z^i g]=2(k-i)z^{i+k-1}fg .
\end{equation}
For the three shifts use $(i,k)=(-1,0),(-1,1),(0,1)$,
respectively. Division by $2(k-i)$ gives the factor
$z^{1+2R_j\beta+\nu}$ times the product of the two child
polynomials evaluated at $z^{1/{\Pi_h}}$. Each bracket doubles
the order, as required for the next level.

Let both child lengths be at most $\ell$. By
Lemma~\ref{lem:moments}, each bracket costs at most
$2\ell b_{2R_jL_h}$. Subtracting the two costs at most
$4\ell b_{2R_jL_h}$. Thus we can take
\[
       J=16^{L_h}S\prod_{0\le j<\log_2 R}4 b_{2R_jL_h},
                     \qquad m=2K_h(B_h+h)+2 .
\]
Indeed the sum levels multiply the length bound by at most
$S$, and no operation increases the profile degrees beyond
$2p_h=m$. With $b_s\le2^{s+1}$ use $\sum_j R_j=R-1$
and $h!\le h^h$ to obtain \eqref{eq:word-bounds}.
For the sharper estimate use $\log(4b_s)=O(\log(2s))$.
Each summand in the logarithm of the product is then
$O(\log(2Rh))$, and there are $\log_2 R$ of them.

At the root $R_j=R$. Take shift zero. The difference of the
resulting words divided by $u^{2RL_h}$ converges in $C^1$ on compact
positive intervals to $z^{1+R\beta}F(z^{1/{\Pi_h}})$. Its prefactor
is positive and $z\mapsto z^{1/{\Pi_h}}$ is a diffeomorphism of
$(0,\infty)$. Each designated root therefore gives a simple
zero of the limit. Choose disjoint compact intervals around these
zeros with opposite endpoint signs and derivative bounded away
from zero. Fix $u>0$ small enough to retain those properties.
The resulting words $A_+,A_-$ meet the asserted bounds.
\end{proof}

\section{Realization by a Li\'enard system}\label{sec:classical}

\begin{lemma}\label{lem:realization}
Let $J\ge1$ and $m\ge2$ be integers. Suppose $A_+,A_-$ are words
of length at most $J$ with profile degrees at most $m$ and
$A_+-A_-$ has $N$ distinct simple positive zeros. For every odd integer
\begin{equation}\label{eq:classical-degree}
                 D\ge 4(m+3)J+11
\end{equation}
there is a real monic polynomial $f$ of degree $D$ with
$f(0)=f'(0)=0$ for which \eqref{eq:model} has at least $N$ nested
hyperbolic limit cycles.
\end{lemma}

The threshold in \eqref{eq:classical-degree} comes from fitting all
the required motions into one polynomial. The background term in
\eqref{eq:field} may have degree $4(m+3)J+9$. Leaving the next
odd degree free lets us prescribe the leading coefficient.

We fix the two words, including all the parameters in their maps,
and $D$. Choose $0<a<b$ so that the $N$ designated zeros are
interior to $[a,b]$. In the application, the small parameter used
to construct the words has already been fixed. We now introduce a
new parameter $k>0$ in the field
\begin{equation}\label{eq:scaled-lienard}
              \dot x=y-F(x),\qquad \dot y=-kx .
\end{equation}
We will take $k\to\infty$ with $J,m,D$, the words and $[a,b]$ fixed,
then choose a single finite $k$ and rescale to \eqref{eq:model}.

The idea is to build one excursion on each side of the $y$-axis.
Mark each by the ordinate $s$ at its point farthest from the axis.
One branch joins that point to the upper axis crossing. Its crossing
ordinate as a function of $s$ will approximate the word assigned to
that side. The other branch joins the same point to the lower crossing.
On each side the lower crossing varies over an exponentially short
interval. We tune two parameters of $F$ to make these intervals
coincide. This pairs each right excursion with a left one. The
principal difficulty is to show that the pairing changes $s$
very little, even though the inverse map from a lower ordinate
to $s$ has an exponentially large derivative.

\subsection{Excursions and a criterion for closure}\label{sec:excursions}
Use the height scale $M_k$ and the small parameter $\mu$ given by
\begin{equation}\label{eq:excursion-scales}
   M_k=k^{m+1},\qquad \mu=\frac{k}{M_k^2}=k^{-2m-1}.
\end{equation}
Introduce the position and normalized ordinate
\[
                    t=x^2/2,\qquad w=y/M_k.
\]
For related descriptions of half-orbits and differentiation
with respect to the turning point, see
\cite[\S2]{quintic} and \cite[\S2, Lemma~2]{feng}.
On side $\sigma=\pm1$ define
\[
    F_\sigma(t)=F(\sigma\sqrt{2t}),\qquad P_\sigma(t)=F_\sigma(t)/M_k.
\]
Away from the axis and turning points, division of $\dot w$ by
$\dot t=x(y-F(x))$ gives $\dd w/\dd t=-\mu/(w-P_\sigma(t))$.

We give the hypotheses separately from the polynomial construction
so that the same estimates apply in Appendix~\ref{sec:restricted}.
Fix a compact parameter set $\Theta$ before taking $k\to\infty$.
Let $F=F_{k,e}$ have bounded degree and coefficients continuous in
$e\in\Theta$ for each $k$. Write
$P=P_{\sigma,k,e}$ for the normalized profile when its indices
are understood. Assume there are constants
\[
   \delta>0,\qquad 0<t_*<1,\qquad c>0
\]
independent of $k$, $e$ and $\sigma$, such that
\begin{equation}\label{eq:profile-hyp}
  \begin{gathered}
     P_{\sigma,k,e}\longrightarrow p_{\sigma,e}
                         \quad\text{in }C^2[0,1+\delta],\\
     P_{\sigma,k,e}(1)=0,\qquad
     P_{\sigma,k,e}'\ge c\quad\text{on }[t_*,1+\delta],\\
     p_{\sigma,e}(0)-\min_{[0,1]}p_{\sigma,e}\ge c .
  \end{gathered}
\end{equation}
The convergence is uniform on $\Theta$ for both signs, and the
conditions on $P$ hold for every sufficiently large $k$.
In particular the $C^2$ norms are bounded uniformly. The positive
slope gives one turning point near $t=1$ for each label. The last
inequality separates the lower axis crossing from the equilibrium.
No uniqueness of a minimizing point is assumed. Having estimates
uniform on $\Theta$ will let us choose $e$ as a function of $k$
only after deriving those estimates.

Label a turning point by its unscaled ordinate $s\in[a,b]$.
There is a unique $T=T_\sigma(s)$ in $[t_*,1+\delta]$ with
$P(T)=s/M_k$, and
\[
    0<T-1\le\frac{b}{M_k c},\qquad
    T_\sigma'(s)=\frac{1}{M_k P'(T)}.
\]
The two graphs $w=U(t,T)$ and $w=L(t,T)$ meet at $P(T)$ and satisfy
\begin{equation}\label{eq:graphs}
   U_t=-\frac{\mu}{U-P},\qquad L_t=\frac{\mu}{P-L},\qquad
   L<P<U\quad(0\le t<T).
\end{equation}
Indeed, near the turning point solve the regular inverse equation
$\dd t/\dd w=(P(t)-w)/\mu$ with $t(P(T))=T$. At $w=P(T)$ the
first derivative vanishes and the second is $-1/\mu$. Factoring
the double zero of $T-t(w)$ and taking a signed square root gives
two analytic inverse branches with expansions
\begin{equation}\label{eq:turn-expansion}
  \begin{aligned}
     U(t,T)&=P(T)+\sqrt{2\mu(T-t)}+O(T-t),\\
     L(t,T)&=P(T)-\sqrt{2\mu(T-t)}+O(T-t).
  \end{aligned}
\end{equation}
For fixed $k$, they are analytic in $\sqrt{T-t}$, $T$ and the
polynomial coefficients near the turning point.

As inward distance $T-t$ increases, either positive gap $r=U-P$
or $r=P-L$ satisfies $\dd r/\dd(T-t)=\mu/r\pm P'$. The derivative
is positive for sufficiently small $r$ and bounded for $r$ bounded
away from zero. Thus both graphs extend to the axis with positive
gaps. The travel time is finite by \eqref{eq:turn-expansion} near the
turn and by $\dot x\ne0$ near the axis. The crossings are transverse.
Their dependence on $T$ and the coefficients is analytic for each
fixed $k$, using $x$ as independent variable near the axis.
Figure~\ref{fig:excursion} illustrates the two branches.

\begin{figure}[htbp]
  \centering
  \includegraphics[width=.95\linewidth]{excursion}
  \caption{Numerical solutions of \eqref{eq:graphs} for $T=1$, $\mu=10^{-3}$
  and $P(t)=(t-1)(t-1/6)^2$ (dashed). The minimum is at $t=13/18$.
  The lower branch follows $P$ closely on $[13/18,1]$ and
  is nearly horizontal to the left of the minimum.}
  \label{fig:excursion}
\end{figure}

For the rest of the proof the notation for the crossings is
\[
  \begin{aligned}
   B_\sigma(s)&=M_k U(0,T_\sigma(s))
                       &&\text{(upper ordinate in $y$)},\\
   \ell_\sigma(s)&=L(0,T_\sigma(s))
                       &&\text{(lower ordinate in $w=y/M_k$)}.
  \end{aligned}
\]
The different units permit finite limits for both maps
in our construction.
We have $B_\sigma'>0$ and $\ell_\sigma'<0$. In fact, differentiating
either graph in $T$ at fixed $P$ gives
$\partial_t W_T=\mu W_T/(W-P)^2$ for $W=U,L$.
By \eqref{eq:turn-expansion}, $U_T>0$ and $L_T<0$ near $T$.
The variational equation preserves these signs up to $t=0$.

Integrating \eqref{eq:graphs} inwards on the upper branch follows
the flow on the left and reverses it on the right. In forward time,
$\dot y=-kx$ is negative for $x>0$ and positive for $x<0$.
The right excursion runs from $B_+(s)$
to $M_k\ell_+(s)$. At this lower point the flow crosses to the left,
where the excursion with label $s'$ runs from $M_k\ell_-(s')$
to $B_-(s')$. The two conditions for closure are therefore
\[
       \ell_+(s)=\ell_-(s'),\qquad B_+(s)=B_-(s').
\]
There is no reason for $s$ and $s'$ to be equal.
Figure~\ref{fig:closed} shows the two labels on a closed orbit.

\begin{figure}[htbp]
  \centering
  \includegraphics[width=\linewidth]{closed.pdf}
  \caption{Schematic closed orbit of \eqref{eq:scaled-lienard},
  in the original coordinates. The flow travels down the right side
  and up the left. Matching the lower ordinates determines the
  left label $s'=\phi_k(s)$. Equality of the upper ordinates is
  the remaining condition for closure.}
  \label{fig:closed}
\end{figure}

\begin{lemma}\label{lem:closure}
Suppose that, for all sufficiently large $k$, the parameters have
been chosen so that
\begin{equation}\label{eq:lower-matches}
   \ell_+(a)=\ell_-(a),\qquad \ell_+(b)=\ell_-(b).
\end{equation}
Define the change of label
\[
              \phi_k=\ell_-^{-1}\circ\ell_+\colon [a,b]\to[a,b].
\]
If both $\phi_k\to\mathrm{Id}$ and $B_\sigma\to A_\sigma$
hold locally in $C^1$ on $(a,b)$, then
\eqref{eq:scaled-lienard} has at least $N$ nested hyperbolic limit
cycles for all sufficiently large $k$.
\end{lemma}

\begin{proof}
By strict monotonicity and \eqref{eq:lower-matches}, the two lower
maps have exactly the same range. Hence $\phi_k$ is an analytic
increasing bijection of $[a,b]$ onto itself. For every $s$ the left
excursion with label $\phi_k(s)$ starts at the lower endpoint of
the right excursion with label $s$. The orbit closes precisely when
\begin{equation}\label{eq:closure}
        \Delta_k(s)=B_+(s)-B_-(\phi_k(s))=0.
\end{equation}
On every compact subinterval of $(a,b)$, the arguments
$\phi_k(s)$ stay in a slightly larger compact subinterval for all
large $k$. The chain rule then gives $\Delta_k\to A_+-A_-$ in $C^1$
on the original subinterval. Around each designated simple zero take a closed interval
where the derivative of the limit is bounded away from zero and the
endpoint signs are opposite. Choose the intervals pairwise disjoint.
Each contains a simple zero of $\Delta_k$ for all sufficiently large $k$.

Neither excursion meets the axis between its endpoints. The first
return to the part of the axis above the equilibrium $(0,F(0))$ is
therefore, locally at each of these orbits,
\begin{equation}\label{eq:return}
                   \Pi=B_-\circ\phi_k\circ B_+^{-1}.
\end{equation}
At a simple zero $s$ of $\Delta_k$ its multiplier is
\[
 \Pi'(B_+(s))=\frac{B_-'(\phi_k(s))\phi_k'(s)}{B_+'(s)}
             =1-\frac{\Delta_k'(s)}{B_+'(s)} .
\]
The first expression is positive since $B_\pm'>0$ and
$\phi_k'(s)=\ell_+'(s)/\ell_-'(\phi_k(s))>0$. The second differs
from one. Thus either the local return or its inverse contracts
a small closed section interval into itself. Every trajectory
meeting its interior accumulates at the fixed point in the
corresponding time direction. No other periodic orbit can do
so, since its image is compact and disjoint from this orbit.
By transversality, the saturation of the open interval by the
local flow gives an open neighborhood of the orbit. This proves
isolation. The right excursion conjugates this return to the
one below the equilibrium.

The upper crossings are distinct, and uniqueness of trajectories
makes the closed curves disjoint. Each is simple and crosses the
axis transversely just twice, once on either side of the equilibrium.
The segment between its crossings lies in its interior. Since each
interior contains the equilibrium, the curves are nested.
\end{proof}

\subsection{A polynomial with prescribed local profiles}\label{sec:profiles}
The polynomial must have quite different sizes in different regions.
In most of $[0,t_*]$ we want $-F$ so large that the
ordinate along an upper branch barely changes. Near each
prescribed point we want $F$ of order one on a spatial scale $k^{-1}$. To this end put
$r_0=2(m+3)$, choose $0<t_1<\cdots<t_J<1$ near zero, and set
\[
    \Omega(t)=\prod_{i=1}^J(t-t_i)^{r_0},\qquad P_0(t)=(t-1)\Omega(t).
\]
The contact order $r_0$ ensures that $M_k P_0$ is $o(1)$ on each
of the intervals $|t-t_i|=O(k^{-1})$. On the last interval
$(t_J,1)$ we need to shape the lower branch. We arrange that
$P_0$ has a unique global minimum on $[0,1]$ at a point
$t^\circ\in(t_J,1)$, with $P_0''>0$ on $[t^\circ,1]$.
Indeed
\[
   \frac{\Omega'}{\Omega}(t)=r_0\sum_{i=1}^J\frac{1}{t-t_i}
\]
is positive and strictly decreasing on $(t_J,1)$.
Thus $(1-t)\Omega'/\Omega$ decreases from $+\infty$ to
zero there. It takes the value one at a unique point
$t^\circ$, the minimum of $P_0$ on this interval.
For $t^\circ\le t\le1$, the inequality
$\Omega''/\Omega\le(\Omega'/\Omega)^2$ gives
\[
       P_0''=2\Omega'-(1-t)\Omega''\ge \Omega'>0.
\]
As all $t_i$ tend to zero, $\sup_{[0,t_J]}|P_0|$ tends to zero while
$P_0(1/2)$ has a strictly negative limit. This ensures the required
global minimum when the $t_i$ are sufficiently close to zero.

On each side, assign its successive maps to $t_J,\ldots,t_1$, in
the order in which the upper graph meets them going inwards. Some
positions may be unused. Put
\[
   \mathcal X=\{\pm\sqrt{2t_i}\mid 1\le i\le J\},\qquad t_\beta=\beta^2/2 .
\]
For $\beta\in\mathcal X$ use the polynomial weight
\[
  \omega_\beta(x)=\frac{x^4(t-1)^2}{\beta^4(t_\beta-1)^2}
    \prod_{\substack{\gamma\in\mathcal X\\ \gamma\ne\beta}}
       \left(\frac{x-\gamma}{\beta-\gamma}\right)^{r_0},
       \qquad t=x^2/2 .
\]
It is nonnegative, equals one at $\beta$, and vanishes to order
$r_0$ at every other signed location. Define
\[
    V_{\beta,k}(t)=
    \begin{cases}
       Q_\beta(k(t_\beta-t)/c_\beta),
                &\text{if $\Psi_{c_\beta,Q_\beta}$ is assigned to $\beta$},\\
       k^2,     &\text{if $\beta$ is unused}.
    \end{cases}
\]
The weights at the two points $x=\pm\sqrt{2t_i}$ are different.
This lets us prescribe the two words independently.

For $e=(e_1,e_2)$ in a small closed ball $\Theta$ about zero define
\begin{equation}\label{eq:field}
\begin{aligned}
   F(x)={}& M_k P_0(t)\bigl(1+x^5(e_1+e_2(t-t^\circ))\bigr)\\
          &-\sum_{\beta\in\mathcal X}\omega_\beta(x)V_{\beta,k}(t)
                +k^{-1}(t-1)x^{D-2}.
\end{aligned}
\end{equation}
The three terms have separate roles. The two parameters change
the lower crossings without moving the contacts or the zero
at $t=1$. In the sum, the weight at $\beta$ selects its prescribed
motion. The last term supplies the leading coefficient.
In $x$, the degree of $P_0(x^2/2)$ is $2Jr_0+2$. The extra
factor in the first term has degree at most seven, giving a
bound of $2Jr_0+9$. For a summand the bound is
\[
  \deg_x\bigl(\omega_\beta(x)V_{\beta,k}(x^2/2)\bigr)
        \le 8+r_0(2J-1)+2m=2Jr_0+2 .
\]
Thus \eqref{eq:classical-degree} gives $F$ exact degree $D$ and
leading coefficient $1/(2k)$. Also $F'(0)=0$.

The sum has coefficients $O(k^m)$ and is divisible by $x^4$.
Consequently every odd power in $F$ is at least $x^5$. This is
why we can work in $C^2$ even at $t=0$ after substituting
$x=\sigma\sqrt{2t}$. Dividing by $M_k=k^{m+1}$ sends all the
corrections in the second line of \eqref{eq:field} to zero in
$C^2[0,1+\delta]$, uniformly in the parameter ball. We obtain
\begin{equation}\label{eq:profile-limit}
   p_{\sigma,e}(t)=P_0(t)\bigl(1+\sigma(2t)^{5/2}(e_1+e_2(t-t^\circ))\bigr).
\end{equation}
Both finite profiles vanish at $1$. Choose $\delta$ and the ball
small enough that the factor multiplying $P_0$ stays in $[1/2,3/2]$.
Strict convexity near $t^\circ$ and the strict gap in values outside a
neighborhood of $t^\circ$ give unique nondegenerate minima near $t^\circ$
for the limiting and finite profiles. Each profile increases from
its minimum up to $1+\delta$ by convexity near $t^\circ$ and the strictly
positive slope of $P_0$ farther to the right. In particular,
\eqref{eq:profile-hyp} holds with some fixed $t_*\in(t^\circ,1)$.

\subsection{The upper crossing}\label{sec:upper}
In the unscaled ordinate $z=M_k U(t,T_\sigma(s))$ the upper graph
starts at $z=s$ and increases going inwards. The
inward velocity and its state derivative are
\begin{equation}\label{eq:upper-speed}
          \frac{k}{z-F_\sigma(t)},\qquad
          -\frac{k}{(z-F_\sigma(t))^2}.
\end{equation}
At a point carrying the map $\Psi_{c_i,Q_i}$, the change of
variable $v=k(t_i-t)/c_i$ removes the numerator $k$.
We want the denominator to tend to $z+Q_i(v)$ on this scale.
Two further estimates are needed. The portions of the branch
between the prescribed points must contribute negligibly, and
passage from the turning point to $t_*$ must preserve both the
initial value $s$ and its derivative to within $o(1)$.

\begin{lemma}\label{lem:upper}
Assume \eqref{eq:profile-hyp}. On each side assign the maps of
$A_\sigma$, in order, to distinct points of $(0,t_*)$ arranged
in decreasing order of $t$. Fix disjoint interval neighborhoods
of the assigned points within $(0,t_*)$. The points and intervals
are independent of $e,k$. Outside these intervals in $[0,t_*]$,
suppose $F_\sigma\le -\gamma_1 k^2$ for some $\gamma_1>0$.
Inside the interval of a point $t_i$ carrying $\Psi_{c_i,Q_i}$
suppose, in the variable $v=k(t_i-t)/c_i$, that
\begin{equation}\label{eq:local-profile}
  \begin{aligned}
   F_\sigma(t_i-c_i v/k)&\longrightarrow -Q_i(v)
                             &&\text{locally uniformly in }v,\\
   F_\sigma(t_i-c_i v/k)&\le -\gamma_2 |v|^{\deg Q_i}
                             &&\text{for }|v|\ge C ,
  \end{aligned}
\end{equation}
where $\gamma_2,C>0$. The second bound is required up to the
endpoints of the chosen interval in $t$. Assume all bounds hold
for sufficiently large $k$, with constants independent of $e$,
and the convergence on bounded $v$-intervals is uniform in $e$.
Then $B_\sigma\to A_\sigma$ in $C^1[a,b]$ uniformly in $e$.
\end{lemma}

\begin{proof}
\emph{From the turn to $t_*$.}
Put $r=U-P$. By \eqref{eq:graphs}, $-r_t=P'+\mu/r$.
Since $r(T,T)=0$, integration gives
\[
 \begin{aligned}
    r(t,T)&\ge\int_t^T P'(v)\,\dd v\ge c(T-t),\\
    r(t,T)^2&=2\int_t^T\bigl(P'(v)r(v,T)+\mu\bigr)\,\dd v
                                          \ge 2\mu(T-t).
 \end{aligned}
\]
In $z(t_*,s)-s=\int_{t_*}^T M_k\mu/r\,\dd t$ use the
square-root bound for $0<T-t\le\mu$ and the linear bound elsewhere.
Since $1-t_*\le T-t_*\le1+\delta$ and $M_k\mu=k^{-m}$
by \eqref{eq:excursion-scales}, for large $k$ this gives
\[
  0\le z(t_*,s)-s
    \le M_k\mu\left(\sqrt{2}+\frac1c\log\frac{T-t_*}{\mu}\right)
    =O(k^{-m}\log k).
\]

To estimate $\partial_s z$ we need $U_T$. It diverges as
$t\uparrow T$, so we use the product $rU_T$ whose limit there
is $\mu$ by \eqref{eq:turn-expansion}. The variational equation
$\partial_t U_T=\mu U_T/r^2$ gives
\[
   \partial_t(rU_T)=-P'U_T,\qquad
   \partial_t(P'r+\mu)=P''r-\frac{P'}r(P'r+\mu).
\]
The two logarithmic derivatives have the same singular term
$-P'/r$. Subtraction gives
\[
   \frac{\dd}{\dd t}\log\frac{rU_T}{P'r+\mu}
                 =-\frac{P''r}{P'r+\mu}.
\]
The logarithm tends to zero at $T$. Its value at $t_*$ is
therefore the integral of $P''r/(P'r+\mu)$ from $t_*$ to $T$.
Writing $C_0$ for a common bound on $\|P''\|_\infty$, we have
\[
 \left|\frac{P''r}{P'r+\mu}-\frac{P''}{P'}\right|
   =\frac{\mu|P''|}{P'(P'r+\mu)}
   \le\frac{C_0\mu}{c(c^2(T-t)+\mu)}.
\]
The integral of this error is $O(\mu|\log\mu|)$. The integral of
$P''/P'$ is $\log(P'(T)/P'(t_*))$. Solving for $U_T$ gives
\[
   \partial_s z(t_*,s)=\frac{U_T(t_*,T)}{P'(T)}
   =\left(1+\frac{\mu}{P'(t_*)r(t_*,T)}\right)
                      \exp\bigl(O(\mu|\log\mu|)\bigr).
\]
The denominator in the correction is at least $c^2(1-t_*)$.
Thus the transfer from $s$ to $z(t_*,s)$ converges to the
identity in $C^1[a,b]$. Both error bounds use only the uniform
constants of \eqref{eq:profile-hyp} and the fixed $m$.

\emph{Between the assigned points.}
Along the rest of the graph we have $z\ge a$. Outside the
chosen intervals, the absolute values in \eqref{eq:upper-speed}
are at most $1/(\gamma_1 k)$ and $1/(\gamma_1^2 k^3)$.
Integrating the first bounds the change of $z$. By the variational
equation, integrating the second bounds the absolute logarithm
of the derivative with respect to the incoming value. The interval
lengths are at most $t_*$, so these transfers converge to the
identity in $C^1$ uniformly in $e$.

\emph{Through an assigned point.}
Write its fixed interval in $t$ as $[t_i-l_i,t_i+h_i]$ with
$l_i,h_i>0$. Going inwards we traverse
\[
                 [-k h_i/c_i,\, k l_i/c_i]
\]
in increasing $v$. To compare this finite passage with
\eqref{eq:elementary}, extend the velocity by zero outside
that range. Write
\[
   g_{k,e}(v,z)=
   \begin{cases}
      c_i/(z-F_\sigma(t_i-c_i v/k)),& -k h_i/c_i\le v\le k l_i/c_i,\\
      0,&\text{otherwise},
   \end{cases}
   \qquad
   g(v,z)=\frac{c_i}{z+Q_i(v)} .
\]
The extension simply keeps the state constant before and after
the passage. For $z\ge a$ and large $k$, the denominator of
the nonzero velocity is at least $a/2$ for $|v|\le C$ and
$a+\gamma_2 |v|^{\deg Q_i}$ for $|v|\ge C$. Thus there is
a common integrable bound
\[
            W_i(v)=\frac{C_i}{1+|v|^{\deg Q_i}}
\]
for both velocities and their first two $z$-derivatives,
independent of $e,k,z$. Here $\deg Q_i\ge2$. On any fixed
$[-V,V]$, the extension is eventually unnecessary. By
\eqref{eq:local-profile} and the lower bounds on the denominators,
$g_{k,e}$ and $\partial_z g_{k,e}$ converge there uniformly
in $e$ and $z\ge a$ to $g$ and $\partial_z g$. It follows that
\[
  \eps_k=\sup_{e\in\Theta}\int_{\R}\sup_{z\ge a}
         \sum_{j=0}^1\bigl|\partial_z^j(g_{k,e}-g)(v,z)\bigr|
                               \,\dd v\longrightarrow0 .
\]
Indeed, first choose $V$ to make $4\int_{|v|>V}W_i(v)\,\dd v$
as small as desired. Only on $[-V,V]$ do we then use convergence as $k$
grows. This is why local convergence in \eqref{eq:local-profile}
suffices on passages of length proportional to $k$.

Let $Z_{k,e}$ and $Z$ be the solutions for these velocities with
the same incoming value $z_0\ge a$ at $-\infty$. Since $g_{k,e}$
is nonincreasing in $z$, for almost every $v$,
\[
    \frac{\dd}{\dd v}|Z_{k,e}-Z|
       \le \sup_{z\ge a}|g_{k,e}(v,z)-g(v,z)|.
\]
Indeed the difference $g_{k,e}(v,Z_{k,e})-g_{k,e}(v,Z)$ has
sign opposite to $Z_{k,e}-Z$ or vanishes. Integrating gives
$\sup_v |Z_{k,e}-Z|\le \eps_k$. For the transfer
$\mathcal T_{k,e}(z_0)=Z_{k,e}(+\infty)$ we have
\[
     \log\mathcal T_{k,e}'(z_0)
        =\int_{\R}\partial_z g_{k,e}(v,Z_{k,e}(v))\,\dd v .
\]
The analogous identity for $\Psi_{c_i,Q_i}$ follows by applying
the variational equation on the compact interval in the variable
$\arctan v$ of Section~\ref{sec:words}. Subtracting the identities
and using $|\partial_z^2 g|\le W_i$ gives
\[
  |\log\mathcal T_{k,e}'(z_0)-\log\Psi_{c_i,Q_i}'(z_0)|
                         \le \eps_k(1+\|W_i\|_{L^1(\R)}).
\]
Both logarithms are nonpositive, so the same bound applies to
the difference of the derivatives. This proves uniform $C^1$
convergence of the transfer through the fixed neighborhood.

For $s\in[a,b]$ the velocity bounds keep all intermediate values
in a fixed compact subset of $[a,\infty)$. The number of transfers
is fixed and their limiting derivatives are uniformly continuous
on this compact set. Applying the chain rule successively proves
the claimed convergence, uniformly for both signs and all $e$.
\end{proof}

We verify these conditions for \eqref{eq:field}. Off small
neighborhoods of all the $t_i$ in $[0,t_*]$, the limiting profiles
in \eqref{eq:profile-limit} are uniformly negative. Thus
$F_\sigma\le -\gamma_3M_k$ there for some $\gamma_3>0$. Near
$\beta=\sigma\sqrt{2t_i}$, choose the neighborhood so that
$\omega_\beta$ is bounded below by a positive constant. The first
term of \eqref{eq:field} is nonpositive there, and all the
weighted polynomials being subtracted are nonnegative.
The final term $k^{-1}(t-1)x^{D-2}$ is positive for $x<0$
in these neighborhoods, since $t<1$ and $D$ is odd. It has
absolute value at most $C_D/k$ on both sides for fixed $D$.
Thus for a constant $\gamma_4>0$ we have
\[
     F_\sigma(t)\le -\gamma_4 V_{\beta,k}(t)+C_D/k .
\]
At an unused location this is at most $-\gamma_4 k^2/2$ for large $k$.

At an assigned location, fix $V>0$ and put $v=k(t_i-t)/c_\beta$.
On $|v|\le V$ we have $|x-\beta|=O_V(k^{-1})$ and
$\omega_\beta(x)=1+O_V(k^{-1})$. The background has a zero
of order $r_0$ and the parameter factor multiplying $P_0$ is
bounded by $3/2$. All other weights vanish to order $r_0$,
and the polynomials they multiply have coefficients $O(k^m)$.
Thus
\[
   \sup_{e\in\Theta,\,|v|\le V}
     |F_\sigma(t_i-c_\beta v/k)+Q_\beta(v)|
        =O_V(k^{m+1-r_0}+k^{m-r_0}+k^{-1})=O_V(k^{-1}).
\]
For $|v|\ge C$ with $C$ sufficiently large, $Q_\beta(v)$
is bounded below by a positive multiple of $|v|^{\deg Q_\beta}$.
The bound $F_\sigma\le -\gamma_4 Q_\beta(v)+C_D/k$ holds
throughout the fixed neighborhood. For large $k$ the error is
at most $\gamma_4 Q_\beta(v)/2$ throughout its two tails,
proving the second estimate of \eqref{eq:local-profile}.
Hence $B_\sigma\to A_\sigma$ in $C^1[a,b]$ uniformly on the
parameter ball.

\subsection{Sensitivity of the lower crossing}\label{sec:lower}
We need to estimate where the lower interval lies, how long
it is, and how its length is distributed over the labels
$s\in[a,b]$. The first two estimates will let us impose exact
agreement of the intervals. Only the third will tell us which
points of the two intervals correspond.

Fix $\sigma,e$ and write $p=p_{\sigma,e}$. Define
\[
  \begin{aligned}
   q(t)&=\min_{t\le v\le1}p(v) &&\text{(running minimum)},\\
   p^{\min}_{\sigma,e}&=q(0) &&\text{(minimum value)},\\
   \mathcal I_{\sigma,e}&=\int_0^1 q'(t)^2\,\dd t &&\text{(limiting action)}.
  \end{aligned}
\]
The lower branch is increasing in $t$ and lies below the
finite profile $P$. The greatest nondecreasing function on
$[0,1]$ bounded above by $p$ is precisely $q$. We will show
that the lower branch approaches $q$.

The function $q$ is Lipschitz with constant at most
$\|p'\|_\infty$. Indeed, for $t_1<t_2$ with $q(t_1)<q(t_2)$,
the first minimum is attained at some $v\in[t_1,t_2)$ and
$q(t_2)-q(t_1)\le p(t_2)-p(v)$. Where $q<p$,
$q$ is locally constant. At every interior point where $q=p$
and $q$ is differentiable, $p-q$ has a minimum of zero, so
$q'=p'$. Thus
\[
       \mathcal I_{\sigma,e}=\int_0^1 p'(t)\,\dd q(t)
             \ge c^2(1-t_*)>0,
\]
since $p'\ge c$ and $q=p$ on $[t_*,1]$. Only portions where
the running minimum rises contribute to the action.
For the cubic in Figure~\ref{fig:excursion}, $q$ is constant on
$[0,13/18]$ and agrees with $p$ thereafter. Its action is
\[
    \int_{13/18}^1 [(t-1/6)(3t-13/6)]^2\,\dd t
      =\frac{11875}{314928}\approx0.037707.
\]
Integrating $p'^2$ from zero would give $389/6480\approx0.060031$.

To relate this quantity to the slow divergence integral,
write $G(x)=p(x^2/2)$ on side $\sigma$. With $\theta$
denoting physical time, the equations in fast time
$\vartheta=M_k\theta$ are
\[
          \frac{\dd x}{\dd\vartheta}=w-F(x)/M_k,\qquad
          \frac{\dd w}{\dd\vartheta}=-\mu x .
\]
The limiting fast field $(w-G(x),0)$ has divergence $-G'(x)$.
In slow time $\zeta=\mu\vartheta$ one has
$\dd w/\dd\zeta=-x$. The reduced motion along a regular
arc of $w=G(x)$ therefore satisfies
$G'(x)\,\dd x/\dd\zeta=-x$. Integrating the divergence
of the limiting fast field in slow time amounts to using
the density
\[
   -G'(x)\,\dd\zeta = G'(x)^2\,\frac{\dd x}{x}
                     =p'(t)^2\,\dd t .
\]
Where $q=p$ this gives the integrand in our action.
The orientation matters. Along the lower arc in forward time,
$t$ decreases on the right and increases on the left. In
\cite[\S2.1, Eq.~(7)]{dpr} at zero offset the same density
occurs on two outer arcs, with opposite contributions.
For the role of slow divergence integrals in bifurcations
of canard cycles see \cite{dr,dmh}. For lower bounds on
Hilbert numbers obtained using canard cycles see \cite{alvarez}. We derive
the estimates we need directly from \eqref{eq:graphs}.

Write
\[
  \rho_\sigma(s)=-\ell_\sigma'(s)>0,\qquad
  \mathcal W_\sigma=\ell_\sigma(a)-\ell_\sigma(b)
                   =\int_a^b\rho_\sigma(s)\,\dd s .
\]
We will see that $\log\mathcal W_\sigma$ is asymptotic to
$-\mathcal I_{\sigma,e}/\mu$. Variation of $\log\rho_\sigma$
\emph{within} the interval of labels involves the smaller scale
\[
                  \kappa=\frac{1}{M_k\mu}=\frac{M_k}{k}=k^m .
\]
Indeed a bounded change in $s$ moves $T$ by $O(M_k^{-1})$.
In \eqref{eq:compression} below, an $O(M_k^{-1})$ change
in the action in the numerator can produce a change of order
$\kappa$ in the exponent. This is why we estimate a logarithmic derivative
as well as the total length.

\begin{lemma}\label{lem:lower}
Under \eqref{eq:profile-hyp}, uniformly in $e$ and $\sigma$,
\begin{equation}\label{eq:two-limits}
  \ell_\sigma(b)\longrightarrow p^{\min}_{\sigma,e},\qquad
  -\mu\log\mathcal W_\sigma
                \longrightarrow \mathcal I_{\sigma,e}.
\end{equation}
Moreover, with $T=T_\sigma(s)$, we have
\begin{equation}\label{eq:compression-derivative}
  \frac{1}{\kappa}\frac{\dd}{\dd s}\log \rho_\sigma(s)
                       =-P'(T)+O(\mu)
\end{equation}
uniformly also in $s\in[a,b]$.
\end{lemma}

\begin{proof}
\emph{Position of the interval.}
Write $r=P-L$ for the gap. For each $T$ put
\[
              q_k(t,T)=\min_{t\le v\le T}P(v).
\]
We claim
\begin{equation}\label{eq:running}
         0\le q_k(t,T)-L(t,T)\le\sqrt{2\mu(T-t)}.
\end{equation}
For $t\le v\le T$ we have $L(t,T)\le L(v,T)\le P(v)$,
which proves the first inequality. Holding $t$ fixed, we have
\[
  \frac{\dd}{\dd v}\bigl(q_k(t,T)-L(v,T)\bigr)_+^2
    =-2\mu\,\frac{\bigl(q_k(t,T)-L(v,T)\bigr)_+}{P(v)-L(v,T)}
    \ge-2\mu \qquad (t\le v<T).
\]
The squared positive part vanishes at $T$. Integration gives
the second inequality. Since $T\ge1$ and $P$ increases past
$1$, the minimum defining $q_k(t,T)$ for $t\le1$ can be taken
over $[t,1]$. Thus
\[
  \|q_k(\cdot,T)-q\|_{C^0[0,1]}\le\|P-p\|_{C^0[0,1]} .
\]
In particular $L(0,T)\to p^{\min}_{\sigma,e}$ uniformly for all the
labels under consideration. The gap condition
in \eqref{eq:profile-hyp} now bounds $r(0,T)$ away from zero,
and the uniform bounds on $P$ and $L$ bound it from above.

\emph{An exact derivative formula.}
The error in \eqref{eq:running} may exceed the entire length
of the lower interval. We therefore estimate the length by
integrating the derivative of the lower ordinate. All
differentiation in $T$ keeps $P$ fixed. The variational equation
and \eqref{eq:graphs} give
\[
   \partial_t L_T=\frac{\mu}{r^2}L_T,\qquad
   \partial_t(rL_T)=(P'-\mu/r)L_T+\frac{\mu}r L_T=P'L_T .
\]
Again multiplication by the gap removes the singularity at
the turn. By \eqref{eq:turn-expansion}, $-rL_T\to\mu$ as
$t\uparrow T$. Since
\[
     \partial_t\log(-rL_T)=\frac{P'}{r}
                          =\frac{1}{\mu}P'\partial_t L ,
\]
integration from $t$ to $T$ gives
\begin{equation}\label{eq:peak-variation}
  -L_T(t,T)=\frac{\mu}{r(t,T)}
        \exp\left(-\frac{1}{\mu}\int_t^T P'(v)\,\dd L(v,T)\right).
\end{equation}
Define the finite-parameter action
\[
               I(T)=\int_0^T P'(t)\,\dd L(t,T),
\]
where the integration is in $t$. At $t=0$, multiplying
\eqref{eq:peak-variation} by $T_\sigma'(s)$ yields
\begin{equation}\label{eq:compression}
       \rho_\sigma(s)=\frac{\mu}{M_k P'(T)r(0,T)}\exp\bigl(-I(T)/\mu\bigr).
\end{equation}

\emph{Length of the interval.}
To pass to the limit we need only the values of $L$,
for which we have \eqref{eq:running}. Integration by parts
transfers the derivative to $P'$,
\begin{equation}\label{eq:action-parts}
   I(T)=P'(T)P(T)-P'(0)L(0,T)-\int_0^T P''(t)L(t,T)\,\dd t .
\end{equation}
Replacing $L$ by $q_k(\cdot,T)$ on the right costs $O(\sqrt\mu)$ by
\eqref{eq:running}. The integral on $[1,T]$ is $O(M_k^{-1})$.
The uniform $C^2$ convergence of $P$ and uniform convergence
of $q_k(\cdot,T)$ on $[0,1]$ now give
\[
     I(T) = p'(1)p(1)-p'(0)q(0)-\int_0^1 p''(t)q(t)\,\dd t+o(1)
          = \mathcal I_{\sigma,e}+o(1),
\]
uniformly in $\sigma,e,s$. In particular, this argument
allows several minimizing points.

For fixed $\sigma,e$ let $I_{\min}$ and $I_{\max}$ be the
extremes of $I(T_\sigma(s))$ on $[a,b]$. Integrating
\eqref{eq:compression}, we find uniform constants $C_1,C_2>0$
such that
\[
   C_1(b-a)\frac{\mu}{M_k}e^{-I_{\max}/\mu}
     \le \mathcal W_\sigma \le
   C_2(b-a)\frac{\mu}{M_k}e^{-I_{\min}/\mu}.
\]
Both extremes differ from $\mathcal I_{\sigma,e}$ by $o(1)$, and
$\mu\log(\mu/M_k)\to0$. This proves the second limit of
\eqref{eq:two-limits}.

\emph{Variation within the interval.}
To estimate $I'(T)$ on the shrinking range of turns we use
\eqref{eq:action-parts}. First we justify the derivative formula
for fixed $k,e,\sigma$. Then we estimate its terms uniformly
as $k\to\infty$.

Let $I_\eps(T)$ denote the right side of
\eqref{eq:action-parts} with the last integral cut off at
$T-\eps$. Differentiating it at fixed $P$ gives
\[
   \begin{aligned}
      I_\eps'(T)={}&P'(T)^2-P'(0)L_T(0,T)
                      -\int_0^{T-\eps}P''(t)L_T(t,T)\,\dd t\\
                   &+P''(T)P(T)-P''(T-\eps)L(T-\eps,T).
   \end{aligned}
\]
For the limit $\eps\downarrow0$, the only singularity to consider
is at $t=T$. Analyticity in $\sqrt{T-t}$ and $T$ in
\eqref{eq:turn-expansion} gives, on differentiating at fixed $t$,
\[
                L_T(t,T)=-\sqrt{\frac{\mu}{2(T-t)}}+O(1).
\]
The remainder is bounded locally uniformly in $T$ for the fixed
profile and fixed $\mu$. Thus the integral of $|P''L_T|$
from $T-\eps$ to $T$ is $O(\sqrt\eps)$ with the same local
uniformity. The last two terms of $I_\eps'$ cancel in the limit
because $L(T-\eps,T)\to P(T)$ locally uniformly and $P''$
is continuous. Since $I_\eps\to I$ and $I_\eps'$ converges
locally uniformly, $I$ is differentiable and $I'$ equals this limit.

For a bound independent of $k,e,\sigma$, return to
\eqref{eq:peak-variation}. On $[t_*,T]$ the action in its
exponent satisfies
\[
              \int_t^T P'\,\dd L\ge c\bigl(P(T)-L(t,T)\bigr).
\]
Using $\dd L=(\mu/r)\,\dd t$ at fixed $T$ gives
\[
   \int_{t_*}^T |L_T|\,\dd t
       \le \int_{L(t_*,T)}^{P(T)} e^{-c(P(T)-v)/\mu}\,\dd v
       \le \mu/c .
\]
The variational equation makes $|L_T|$ increasing in $t$, so on
$[0,t_*]$ it is bounded by its average on $[t_*,T]$, at most
$\mu/(c(1-t_*))$. Thus
\[
           |L_T(0,T)|+\int_0^T |L_T|\,\dd t=O(\mu).
\]
Together with the uniform $C^2$ bounds, the derivative formula
just proved now yields
\begin{equation}\label{eq:action-derivative}
 \begin{aligned}
  I'(T)&=P'(T)^2-P'(0)L_T(0,T)-\int_0^T P''(t)L_T(t,T)\,\dd t\\
       &=P'(T)^2+O(\mu).
 \end{aligned}
\end{equation}

Finally, taking the logarithmic derivative of
\eqref{eq:compression} and using $T_\sigma'=1/(M_k P'(T))$ gives
\[
  \frac{(\log \rho_\sigma)'(s)}{\kappa}
    =-\frac{I'(T)}{P'(T)}
       +\frac{\mu}{P'(T)}
             \left(-\frac{P''(T)}{P'(T)}
                       +\frac{L_T(0,T)}{r(0,T)}\right).
\]
Here $\partial_T r(0,T)=-L_T(0,T)$ and $M_k\mu\kappa=1$.
The parentheses are uniformly bounded. Substituting
\eqref{eq:action-derivative} proves \eqref{eq:compression-derivative}.
\end{proof}

\subsection{Comparison at a common lower crossing}\label{sec:relabel}
Suppose the lower intervals have been made to coincide.
For $s<b$, the fraction of the total length lying between
the crossings at $b$ and $s$ is
\[
          \frac{\ell_\sigma(s)-\ell_\sigma(b)}{\mathcal W_\sigma}.
\]
This fraction is the same for a pair of labels giving the
same crossing. But as $k\to\infty$ the fraction tends to zero at
every fixed interior label, so its limit cannot distinguish them.
We recover $s$ from the \emph{logarithm} of the fraction
divided by $\kappa$. By \eqref{eq:compression-derivative}
the slope of the profile at $1$ sets the scale on each side.
In Section~\ref{sec:lower-matching} and
Appendix~\ref{sec:restricted} we secure the same limiting
slope on both sides. This is the extra condition needed for
the following comparison.

\begin{lemma}\label{lem:relabel}
Assume \eqref{eq:profile-hyp}. Suppose that for a choice $e=e(k)$
the matches \eqref{eq:lower-matches} hold and that
$p_{\sigma,e(k)}'(1)\to c_*>0$ for both signs. Then
$\phi_k\to\mathrm{Id}$ uniformly on $[a,b]$ and $\phi_k'\to1$
locally uniformly on $[a,b)$.
\end{lemma}

\begin{proof}
By \eqref{eq:profile-hyp} and $T_\sigma(s)=1+O(M_k^{-1})$,
$P_{\sigma,k,e(k)}'(T_\sigma(s))\to c_*$ uniformly in $s$.
It follows from \eqref{eq:compression-derivative} that
$(\log \rho_\sigma)'/\kappa\to-c_*$ uniformly on $[a,b]$.
For $0<\xi<c_*$, all sufficiently large $k$ and $0\le h\le b-s$,
\[
   e^{-\kappa(c_*+\xi)h}
       \le \frac{\rho_\sigma(s+h)}{\rho_\sigma(s)}
       \le e^{-\kappa(c_*-\xi)h}.
\]
Consequently the integral of $\rho_\sigma$ from $s$ to $b$
is concentrated on a scale $\kappa^{-1}$ near $s$.
More precisely, integrating in $h$ and multiplying by $\kappa$ gives
\[
 \frac{1-e^{-\kappa(c_*+\xi)(b-s)}}{c_*+\xi}
 \le\frac{\kappa(\ell_\sigma(s)-\ell_\sigma(b))}{\rho_\sigma(s)}
 \le\frac{1-e^{-\kappa(c_*-\xi)(b-s)}}{c_*-\xi}.
\]
For $b-s$ bounded below by a positive constant, both
exponentials tend uniformly to zero. Letting $\xi\downarrow0$ gives
\begin{equation}\label{eq:tail-ratio}
   \frac{\kappa(\ell_\sigma(s)-\ell_\sigma(b))}{\rho_\sigma(s)}
                        \longrightarrow \frac{1}{c_*}
\end{equation}
locally uniformly on $[a,b)$. Dividing this relation at $s$ by
the one at $a$ shows that the fraction of the total length
is $(1+o(1))\,\rho_\sigma(s)/\rho_\sigma(a)$. Taking logarithms
and integrating $(\log\rho_\sigma)'/\kappa$ from $a$ to $s$
gives
\begin{equation}\label{eq:tail-log}
   \frac{1}{\kappa}\log
   \frac{\ell_\sigma(s)-\ell_\sigma(b)}
        {\ell_\sigma(a)-\ell_\sigma(b)}
                     \longrightarrow -c_*(s-a)
\end{equation}
with the same uniformity.

The two left sides in \eqref{eq:tail-log} agree exactly
at $s$ on the right and $\phi_k(s)$ on the left. We first bound
$\phi_k(s)$ between two labels independent of $k$ so as to use this estimate
only away from $b$. Given $a<s_1<s<s_2<b$, the limiting value
at $s$ lies strictly between the limits at $s_1,s_2$.
Thus for large $k$ the value at $s$ on the right lies between
the values at $s_1,s_2$ on the left. By strict monotonicity,
$s_1<\phi_k(s)<s_2$. This proves pointwise convergence at
every interior point. The maps fix both endpoints. On a finite
grid that includes the endpoints, monotonicity bounds
$\sup|\phi_k(s)-s|$ by the largest error on the grid plus
the mesh size. This proves uniform convergence on $[a,b]$.

Implicit differentiation gives
$\phi_k'(s)=\rho_+(s)/\rho_-(\phi_k(s))$. The two densities
can both be exponentially small. To compare them, use the
\emph{exact} equality
\[
        \ell_+(s)-\ell_+(b)=\ell_-(\phi_k(s))-\ell_-(b)>0
                     \qquad(s<b).
\]
Dividing each density into $\kappa$ times this common length
turns their quotient into
\[
        \phi_k'(s)=
        \frac{\kappa(\ell_-(\phi_k(s))-\ell_-(b))/\rho_-(\phi_k(s))}
             {\kappa(\ell_+(s)-\ell_+(b))/\rho_+(s)} .
\]
Fix $0<h<b-a$. For $s\in[a,b-h]$, uniform convergence of
$\phi_k$ puts both arguments in $[a,b-h/2]$ for large $k$.
Let $\eps_k$ be the maximum absolute error in
\eqref{eq:tail-ratio} on that larger interval for either sign.
Then $\eps_k\to0$ and
\[
     \sup_{a\le s\le b-h}|\phi_k'(s)-1|
                    \le\frac{2\eps_k}{1/c_*-\eps_k}\longrightarrow0 .
\]
At $b$ the common length vanishes. The interior intervals used
in Lemma~\ref{lem:closure} are covered by the estimate above.
\end{proof}

\subsection{Choosing the two parameters}\label{sec:lower-matching}
\begin{proof}[Proof of Lemma~\ref{lem:realization}]
Use the polynomial \eqref{eq:field}. We seek a zero of
the continuous map
\begin{equation}\label{eq:matching-map}
    \Xi_k(e)=\bigl(\ell_+(b)-\ell_-(b),\,
                         -\mu\log(\mathcal W_+/\mathcal W_-)\bigr).
\end{equation}
The components vanish exactly when the left endpoints
and lengths, respectively, of the two intervals of lower
ordinates agree. The difference of the lengths would
tend to zero for every $e$. Taking the logarithm
as in Lemma~\ref{lem:lower} gives a second condition in the
limit. More precisely, $\Xi_k$ converges uniformly to
\[
           \Xi(e)=(p^{\min}_{+,e}-p^{\min}_{-,e},\, \mathcal I_{+,e}-\mathcal I_{-,e}).
\]
For the profiles \eqref{eq:profile-limit} the minimum is attained
at a unique point $t^\circ_{\sigma,e}$ near $t^\circ$. The running minimum
is constant up to $t^\circ_{\sigma,e}$ and then equals $p_{\sigma,e}$.
Hence
\[
      \mathcal I_{\sigma,e}=\int_{t^\circ_{\sigma,e}}^1 (p_{\sigma,e}')^2\,\dd t .
\]
Nondegeneracy of the minimum gives smooth dependence of
$t^\circ_{\sigma,e}$ on $e$. In particular $\Xi$ is smooth,
with $\Xi(0)=0$.

The first parameter changes the minimum to first order.
The factor $t-t^\circ$ in \eqref{eq:field} was chosen so that
the second can change the action while leaving the minimum
unchanged to first order. Indeed, on the positive side the
profile variations in the two directions are
\[
     V_1(t)=P_0(t)(2t)^{5/2},\qquad V_2(t)=V_1(t)(t-t^\circ).
\]
At $e=0$ the motion of the minimizing point contributes
nothing to the derivative of either the minimum or the action,
because $P_0'(t^\circ)=0$. The derivatives of the minimum value
are therefore $V_1(t^\circ)\ne0$ and $V_2(t^\circ)=0$. For the action
we have
\[
    \left.\partial_{e_2} \mathcal I_{+,e}\right|_{e=0}
      =2\int_{t^\circ}^1 P_0'V_2'\,\dd t
      =-2\int_{t^\circ}^1 P_0''V_2\,\dd t>0 .
\]
Here $V_2(1)=0$, and $P_0''>0$, $V_2<0$ on $(t^\circ,1)$.
The variations on the negative side have opposite signs. Thus
\[
     \Xi'(0)=2
          \begin{pmatrix}
            V_1(t^\circ)&0\\
            *&-2\int_{t^\circ}^1 P_0''V_2\,\dd t
          \end{pmatrix}
\]
is invertible.

Choose a closed ball about zero of radius $r_*>0$ in the domain
of the local inverse $\Xi^{-1}$ with $\Xi^{-1}(0)=0$. Take it
small enough that $\Xi^{-1}(v)\in\Theta$ throughout the ball. For
$|v|\le r_*$ we have
\[
     |v-\Xi_k(\Xi^{-1}(v))|
                    \le \sup_{e\in\Theta}|\Xi(e)-\Xi_k(e)|\to0 .
\]
When the bound is less than $r_*$, Brouwer's theorem gives a
fixed point $v_k$ of $v\mapsto v-\Xi_k(\Xi^{-1}(v))$ in the ball.
The same bound gives $v_k\to0$. Thus $e(k)=\Xi^{-1}(v_k)\to0$
and $\Xi_k(e(k))=0$. This enforces \eqref{eq:lower-matches}
without differentiating the exponentially small interval lengths
with respect to the parameters.

Convergence of $e(k)$ to zero has a separate role. By
\eqref{eq:profile-limit} the slopes at $1$ are
\[
    p_{\sigma,e}'(1)=P_0'(1)
                  \bigl(1+\sigma\,2^{5/2}(e_1+e_2(1-t^\circ))\bigr).
\]
At $e=e(k)$ they therefore tend to the same $P_0'(1)>0$.
Lemma~\ref{lem:relabel} gives the required convergence of
$\phi_k$. The uniform convergence of $B_\sigma$ proved in
Section~\ref{sec:upper} still holds at $e=e(k)$.
Lemma~\ref{lem:closure} now provides the $N$ cycles of
\eqref{eq:scaled-lienard}. Fix a finite $k$ large enough for all
of them.

To restore \eqref{eq:model}, write $\theta$ for physical time and put
\[
  x=\lambda_k X,\qquad y=F(0)+\lambda_k\sqrt{k}\,Y,\qquad
  \tau=\sqrt{k}\,\theta,\qquad
  \lambda_k=(2k^{3/2})^{1/(D-1)}.
\]
In $(X,Y,\tau)$ the system is \eqref{eq:model} with
\[
                   f(X)=\frac{F(\lambda_k X)-F(0)}{\lambda_k\sqrt{k}}.
\]
It satisfies $f(0)=f'(0)=0$ and its degree-$D$ coefficient is
$\lambda_k^{D-1}/(2k^{3/2})=1$. The coordinate and time changes
preserve nesting, isolation and the return multipliers.
\end{proof}

\subsection{Exact degree and integer coefficients}\label{sec:integer}
\begin{lemma}\label{lem:integer}
Suppose \eqref{eq:model} with a real polynomial $f$ of degree $D$
and $f(0)=f'(0)=0$ has $N$ nested hyperbolic limit cycles.
For any $d>D$ the same conclusion holds with a monic polynomial
of degree $d$ in $\Z[x]$. Its coefficients below degree $d$
can be chosen to have the same signs and zeros as those of $f$.
\end{lemma}

\begin{proof}
Hyperbolicity gives persistence under sufficiently small coefficient
perturbations in degree at most $d$, by the implicit function theorem
for the transverse first returns. The continued cycles remain
hyperbolic and nested, as they can be kept arbitrarily close to
the original ones. Approximate $f$ by a rational polynomial $g$
of degree $D$, preserving signs and zero coefficients, so that
all $N$ cycles persist. For sufficiently large multiples $\Lambda$
of a common denominator of $g$, the polynomial
$g(X)+\Lambda^{1-d}X^d$ still retains these cycles. The scaling
$(X,Y)=\Lambda(u,v)$ gives \eqref{eq:model} with polynomial
\begin{equation}\label{eq:integer}
                    u^d+\Lambda^{-1}g(\Lambda u).
\end{equation}
Every term of $g$ has degree at least two, so $\Lambda^{-1}g(\Lambda u)$
has integer coefficients with the required signs and zeros.
\end{proof}

\begin{proof}[Proof of Proposition~\ref{prop:lienard-transfer}]
With the $J,m$ of Lemma~\ref{lem:words}, apply
Lemma~\ref{lem:realization} at the odd degree $D=4(m+3)J+11$.
Lemma~\ref{lem:integer} retains the cycles at any $d>D$.
For the extra condition use Proposition~\ref{prop:restricted}
at $D=d-2$ and again apply Lemma~\ref{lem:integer}.
\end{proof}

For the formula of Lemma~\ref{lem:formula} take $h=\lceil\sqrt n\rceil$.
Since $R\le n^{1/4}$, both $Rh$ and $\log m$ are
$o(n/\sqrt{\log n})$. By \eqref{eq:word-bounds} the sufficient
degree in Proposition~\ref{prop:lienard-transfer} is at most
$\exp(A n/\sqrt{\log n})$ for some absolute $A>0$.
The choice \eqref{eq:choice} proves Theorem~\ref{thm:main}(2).

If $f$ in \eqref{eq:model} were odd, central inversion would
exchange an upper branch with a lower branch. After undoing the
normalization, $F(x)+F(-x)$ would be constant. Thus
$P_+'+P_-'=0$, incompatible with \eqref{eq:profile-hyp}.
Appendix~\ref{sec:restricted} uses one even term to overcome
this obstruction.

\subsection{Bounding the coefficient height by search}\label{sec:heights}
The dilation \eqref{eq:integer} gives no estimate of the
height $\max_j|f_j|$. For a degree covered by \S\ref{sec:effective},
search over admissible integer $f$, counts $N$ and the certificates
below. Test $N>d^{c\sqrt{\log\log d}}$ by refining rational
bounds. Run the searches in parallel so equality never stalls them.

Use $N$ disjoint closed rational intervals of initial ordinates
$s<0$. Adjoin $\dot z=-f'(x)$ with initial state $(0,s,0)$.
On each interval certify the following with rational times
$0<t_0<t_1<T$. Require $\dot x<0$ through $t_0$ and avoidance
of the closed negative vertical ray from $t_0$ to $t_1$.
Require $x(t_1)>0>x(T)$ and $\dot x<0,\ y<0,\ z\ne0$ on
$[t_1,T]$. At the two endpoint inputs require opposite strict
signs of $y-s$ whenever $x=0$ in this window.
The first return varies continuously, so there is a fixed point.
Its multiplier is $\exp z$ at the return by the divergence
formula. Each resulting simple closed curve crosses the ray
just once, hence surrounds the origin. The cycles are distinct
and nested.

For clarity, here is one search for enclosures, in the spirit
of Collins and Gra\c{c}a \cite{collins}. For the augmented field
$V$, try rational polynomial maps $Z(t,s)$ with the exact initial
data and $\|\partial_t Z-V(Z)\|_\infty<\delta$ on the time-input
rectangle. Require the tube of radius $T\delta\,3^{\lceil LT\rceil}$
around $Z$ to lie inside a rational box where $V$ is $L$-Lipschitz,
and impose the tests above throughout the tube, using $V$ for
velocities. Take positive rational $\delta,L$ and the maximum norm.
These are decidable polynomial inequalities over the reals.
Gronwall's inequality and continuation enclose the true flow.

Around each of our hyperbolic returns the tests hold on a small
interval and time window, with strict margins. Even the endpoint
test is open, since it requires $x\ne0$ or the specified strict
sign. Approximate the continuous time derivative of the flow
uniformly by rational polynomials and integrate in time. The
residual and tube radius can thus be made arbitrarily small
at fixed box, $L$ and $T$. Theorem~\ref{thm:main} and \S\ref{sec:effective}
ensure the search halts. The first witness gives a computable
upper bound on the least possible height. We cannot guarantee
minimality or estimate the bound's growth or the running time.

\clearpage
\appendix
\section{A quadratic even part}\label{sec:restricted}

We prove the additional assertion of Theorem~\ref{thm:main} for
odd degrees. The polynomial \eqref{eq:field} has many even powers.
To retain only a positive quadratic term after normalization, we
will require
\begin{equation}\label{eq:profile-average}
   \frac{P_{+,k,e}(t)+P_{-,k,e}(t)}{2}=t-1,\qquad t=x^2/2 .
\end{equation}
At any $t<1$ where one limiting profile vanishes, the
other must have value $2(t-1)$. Consequently the two sides
can no longer use the same points $t_i$. We will give them
alternating zeros in $(3/5,1)$, then use the interval $[0,3/5]$
to adjust the lower crossings. The following proposition
replaces Lemma~\ref{lem:realization}.

\begin{proposition}\label{prop:restricted}
Let $A_+,A_-,J,m,N$ satisfy the hypotheses of
Lemma~\ref{lem:realization}. For some absolute constant $C$
and every odd $D\ge C(m+J)^{76}$ the conclusion of that lemma
holds with
\[
                  f(x)=\lambda x^2+G(x),\qquad
                  \lambda>0,\qquad G\ \text{odd}.
\]
\end{proposition}

Fix the words $A_+,A_-$ and an interval $[a,b]\subset(0,\infty)$
containing the designated zeros of $A_+-A_-$ in its interior.
Round $m$ up to an even integer if necessary and set
\[
       r_A=m+2,\qquad \nu_A=4J+3,\qquad K\ge m+J,\quad K\in\Z .
\]
Here $r_A$ is the order of the zeros and $\nu_A$ their total number
on the two sides below $t=1$. We will first construct the
limiting profiles for every $K$ larger than an absolute
constant, with estimates uniform in the allowed $m,J$.
We will then \emph{fix} $K$ of order $m+J$. Only then
will $k$ tend to infinity, as in Section~\ref{sec:classical}.
The power $76$ is sufficient for one polynomial approximation
below. Its precise value has no bearing on superpolynomial
growth.

\subsection{Alternating zeros of high order}
We combine a function concentrated near $t=3/4$, an oscillating
polynomial and a polynomial that increases the order of contact
with $\pm1$. Let $T_{\nu_A}$ be the Chebyshev polynomial given by
$T_{\nu_A}(\cos v)=\cos(\nu_A v)$. Put
\begin{align*}
 u(t)&=\frac{t^{3K+5/2}(1-t)^K}
             {\max_{0\le v\le1}v^{3K+5/2}(1-v)^K},\\
 \Phi(z)&=\frac{\displaystyle\int_0^z(1-v^2)^{r_A/2-1}\,\dd v}
                 {\displaystyle\int_0^1(1-v^2)^{r_A/2-1}\,\dd v},
 \qquad h_0(t)=\Phi(T_{\nu_A}(u(t))).
\end{align*}
Both $T_{\nu_A}$ and $\Phi$ are odd polynomials. Since $u$ is $t^{5/2}$
times a polynomial in $t$, so is $h_0$. Hence
$\operatorname{sgn}(x)h_0(x^2/2)$ is an odd polynomial divisible
by $x^5$, of degree at most $(8K+5)\nu_A(r_A-1)=O(K^3)$.
On $[0,1]$ we have $|h_0|\le1$ and $h_0(0)=h_0(1)=0$.

Call a point where $|h_0(t)|=1$ a contact. Since $\Phi$ increases
strictly on $[-1,1]$ and fixes the endpoints, the contacts are
precisely the solutions
\[
      u(t)=\cos(j\pi/\nu_A),\qquad 0\le j\le (\nu_A-1)/2,\qquad j\in\Z.
\]
At these points $h_0(t)=(-1)^j$. The function $u$ has a unique
nondegenerate maximum at $(3K+5/2)/(4K+5/2)$ and is strictly
monotone on either side. There is one contact for $j=0$ and two
for every other $j$. The indices $0,2,\ldots,2J$ give $2J+1$
contacts with $h_0=1$. The indices $1,3,\ldots,2J+1$ give
$2J+2$ with $h_0=-1$. They alternate in sign as $t$ increases.
Only $J$ on each side are needed, and the surplus contacts
will be suppressed by interpolation.

At each contact $1-|T_{\nu_A}(u(t))|$ has a zero of order two. For $j>0$
this follows from the nondegenerate interior extrema of $T_{\nu_A}$, and
for $j=0$ from $T_{\nu_A}'(1)=\nu_A^2$ and the maximum of $u$. Since
$1-|\Phi(z)|$ vanishes to order $r_A/2$ at $z=\pm1$, the order of
vanishing of $1-|h_0|$ is exactly $r_A$.

We will use the interval $[0,3/5]$ for the perturbations. There
$h_0$ and $h_0'$ are $O(K^{-A})$ for every fixed $A>0$.
Write the numerator of $u$ as $t^{5/2}g(t)^K$ with
$g(t)=t^3(1-t)$. Its derivative is
\[
         \tfrac52 t^{3/2}g(t)^K+Kt^{5/2}g(t)^{K-1}g'(t).
\]
The denominator is at least $(3/4)^{5/2}g(3/4)^K$. Since $g$
has its maximum at $3/4$ and increases up to that point, we have
\[
    \|u\|_{C^1[0,3/5]}=O(K\beta^{K-1}),\qquad
      \beta=g(3/5)/g(3/4)<1,\qquad \|u'\|_{C^0[0,1]}=O(K).
\]
Also $|T_{\nu_A}'|\le\nu_A^2$ on $[-1,1]$ by
$|\sin(\nu_A v)|\le\nu_A|\sin v|$. On the same interval
$|\Phi'|\le r_A/2$, since its denominator is at least
$\int_0^1(1-v)^{r_A/2-1}\,\dd v=2/r_A$. Both polynomials
vanish at zero. Thus
\[
     \|h_0\|_{C^1[0,3/5]}=O(K^4\beta^{K-1}),\qquad
     \|h_0'\|_{C^0[0,1]}=O(K^4)
\]
uniformly for $m+J\le K$. In particular, all contacts lie in
$(3/5,1)$ for sufficiently large $K$. Figure~\ref{fig:contacts}
shows their arrangement.

\begin{figure}[htbp]
  \centering
  \includegraphics[width=.98\linewidth]{contacts.pdf}
  \caption{The function $h_0$ near its seven contacts for $K=16$,
  $m=2$ and $J=1$. The marked points with $h_0=-1$ give zeros
  of the limiting right profile and those with $h_0=1$ give zeros
  of the limiting left profile. This choice of $K$ illustrates
  the contacts only. Here $|h_0(3/5)|\approx0.24$.}
  \label{fig:contacts}
\end{figure}

\subsection{Controlling the lower crossings}
The average constraint \eqref{eq:profile-average} means that
lowering one profile at a given point raises the other. We use
two disjoint bumps, each deepening the minimum on one side.
Exchanging their heights will reverse which minimum is lower.
Exchanging their widths will reverse which running minimum has
the larger action, regardless of the heights.

Choose the centers and the extreme half-widths to be
\[
    \tau_+=1/20,\qquad \tau_-=1/10,\qquad
    W=1/1000,\qquad \eta=K^{-12}.
\]
The centers are far enough apart to separate intervals of
half-width $W$, yet close enough to zero that even the
smaller relative height $1/4$ makes the depth exceed one.
The larger relative height $2/5$ more than compensates for the difference
between $1-\tau_+$ and $1-\tau_-$ while keeping both
heights below $1/2$. The much smaller width $\eta$ is chosen
so that a fixed rise of the running minimum across distance
$\eta$ gives a lower bound of order $\eta^{-1}$ for the action.
This will dominate the $O(K^4)$ contribution from the region
of the contacts.

For $e=(e_1,e_2)\in\Theta=[0,1]^2$ put
\begin{align*}
   (\alpha_+,\alpha_-)&=(1-e_1)(1/4,2/5)+e_1(2/5,1/4),\\
   (\eta_+,\eta_-)&=(1-e_2)(\eta,W)+e_2(W,\eta).
\end{align*}
With $\chi(v)=(1-v^2)_+^3$ define
\[
       b_e(t)=\sum_{\sigma=\pm1}\sigma\alpha_\sigma
                \chi\bigl((t-\tau_\sigma)/\eta_\sigma\bigr).
\]
The intervals $I_\sigma=[\tau_\sigma-\eta_\sigma,\tau_\sigma+\eta_\sigma]$
are disjoint and lie in a fixed compact subinterval of $(0,3/5)$.

We need a polynomial perturbation that is odd in $x$ after
multiplication by $\operatorname{sgn}(x)$, has no terms below
degree five, and vanishes at $t=1$. We therefore approximate
\[
             g_e(t)=\frac{b_e(t)}{t^{5/2}(1-t)}
\]
extended by zero to both endpoints. Write $C_e$ for its Bernstein
approximation of order $K^{76}$. Uniformly in $e$,
\begin{equation}\label{eq:restricted-approx}
    \|g_e\|_{C^2[0,1]}=O(\eta^{-2}),\qquad
    \|C_e-g_e\|_{C^1[0,1]}=O(K^{-14}).
\end{equation}
Indeed $\chi$ is $C^2$ and each differentiation of a bump
costs at most a factor $\eta^{-1}$. The reciprocal of $t^{5/2}(1-t)$
has bounded $C^2$ norm on the fixed region of the bumps.

For the approximation, write $(\mathcal B_j g)(t)=\mathbb E[g(X/j)]$
where $X$ has binomial distribution with parameters $j,t$.
Since $\mathbb E[X/j]=t$ and $\operatorname{Var}(X/j)\le1/(4j)$,
\[
      \|\mathcal B_j g-g\|_\infty
                  \le \frac{\|g'\|_\infty}{2\sqrt{j}}.
\]
For $j\ge2$ differentiation of the binomial sum gives
\[
   (\mathcal B_j g)'(t)
     =\sum_{i=0}^{j-1}\binom{j-1}{i}t^i(1-t)^{j-1-i}
              j\int_{i/j}^{(i+1)/j} g'(v)\,\dd v.
\]
Since $i/(j-1)\in[i/j,(i+1)/j]$, this yields
\[
 \begin{aligned}
 \|(\mathcal B_j g)'-\mathcal B_{j-1}g'\|_\infty
       &\le \|g''\|_\infty/j,\\
 \|(\mathcal B_j g)'-g'\|_\infty
       &\le \|g''\|_\infty\bigl(j^{-1}+(2\sqrt{j-1})^{-1}\bigr).
 \end{aligned}
\]
With $j=K^{76}$ this bounds the $C^1$ error by
$O(K^{24}K^{-38})=O(K^{-14})$, which is $o(\eta)$.
This explains the choice of exponent in Proposition~\ref{prop:restricted}.

We still must preserve the contacts exactly, despite the error
of polynomial approximation. Set
\begin{equation}\label{eq:restricted-profiles}
 \begin{aligned}
    h_{1,e}(t)&=t^{5/2}(1-t)C_e(t),\\
    h_e&=h_0+(1-h_0^2)h_{1,e},\\
    p_{\sigma,e}(t)&=(t-1)(1+\sigma h_e(t)).
 \end{aligned}
\end{equation}
By \eqref{eq:restricted-approx}, $|h_{1,e}|<0.45$ on $[0,1]$
for large $K$. In the factorization
\[
  1+\sigma h_e=(1+\sigma h_0)
                 \bigl(1+\sigma(1-\sigma h_0)h_{1,e}\bigr)
\]
the second factor is therefore at least $0.1$. Both
$1+h_e$ and $1-h_e$ are nonnegative, so $|h_e|\le1$.
The zeros of $p_{\sigma,e}$ below $1$ are exactly the
contacts where $h_0=-\sigma$, still of order $r_A$. Elsewhere below
$1$ it is strictly negative. Both profiles have value $-1$ at $0$,
value zero and slope one at $1$. As for $h_0$,
$\operatorname{sgn}(x)h_e(x^2/2)$ is an odd polynomial divisible
by $x^5$, now of degree $O(K^{76})$. Its coefficients are
continuous in $e$ since the Bernstein coefficients are values
of $g_e$ at fixed points. By \eqref{eq:restricted-approx},
$\|h_{1,e}-b_e\|_{C^1[0,1]}=O(K^{-14})$. To pass to $h_e$ use
\[
     h_e-b_e=(h_{1,e}-b_e)+h_0-h_0^2 h_{1,e}.
\]
On $[0,3/5]$ the $C^1$ norm of $h_{1,e}$ is $O(\eta^{-1})$.
Even after multiplication by this bound, the $C^1$ norm of
$h_0$ there decays faster than any power of $K^{-1}$. On
$[3/5,1]$ the bumps vanish, so $h_{1,e}$ has $C^1$ norm
$O(K^{-14})$ there. Using $|h_0|\le1$ and $h_0'=O(K^4)$,
we obtain the uniform bounds
\begin{equation}\label{eq:bump-bounds}
    \|h_e-b_e\|_{C^1[0,3/5]}=O(\eta),\qquad
    \|h_e'\|_{C^0[3/5,1]}=O(K^4).
\end{equation}

\begin{lemma}\label{lem:restricted-signs}
For \eqref{eq:restricted-profiles} define $p^{\min}_{\sigma,e}$ and
$\mathcal I_{\sigma,e}$ as in Lemma~\ref{lem:lower}. The vector
\[
               \Xi(e)=(p^{\min}_{+,e}-p^{\min}_{-,e},\, \mathcal I_{+,e}-\mathcal I_{-,e})
\]
has $i$-th component strictly positive on $e_i=0$ and strictly
negative on $e_i=1$, for $i=1,2$. The inequalities hold uniformly
in the other parameter for all sufficiently large $K$.
\end{lemma}

\begin{proof}
Outside $I_\sigma$ we have $p_{\sigma,e}\ge-1-O(\eta)$.
Indeed, on $[0,3/5]$ the other bump raises the profile by
\eqref{eq:bump-bounds}, and on $[3/5,1]$ we have
$p_{\sigma,e}\ge-4/5$ since $|h_e|\le1$. Evaluating at $\tau_\sigma$
and bounding the depth over $I_\sigma$ give
\[
  (1-\tau_\sigma)(1+\alpha_\sigma)-O(\eta)
    \le -p^{\min}_{\sigma,e}
    \le (1-\tau_\sigma+W)(1+\alpha_\sigma)+O(\eta).
\]
In particular each minimum lies strictly below the axis value
$-1$, with a uniform gap. On $e_1=0$ the upper bound for the right
depth is $0.951\cdot1.25+O(\eta)$ and the lower bound for the
left depth is $0.9\cdot1.4-O(\eta)$. On $e_1=1$ the right depth
is at least $0.95\cdot1.4-O(\eta)$ and the left depth is at most
$0.901\cdot1.25+O(\eta)$. This proves the signs of the first
component.

On the faces $e_2=0$ and $e_2=1$, let $\sigma$ denote the side
with $\eta_\sigma=\eta$. Write $q_{\sigma,e}$ for the running
minimum on this side. At $\tau_\sigma$ it is at most
$-0.9\cdot1.25+O(\eta)$, whereas at $\tau_\sigma+\eta$
it is at least $-1-O(\eta)$. Indeed the whole remaining
interval lies beyond the narrow bump. The rise is at least
$0.1$ for large $K$. By Cauchy--Schwarz,
\[
    \mathcal I_{\sigma,e}\ge
      \frac{\bigl(q_{\sigma,e}(\tau_\sigma+\eta)
                       -q_{\sigma,e}(\tau_\sigma)\bigr)^2}{\eta}
                    \ge 0.01/\eta .
\]

For the opposite side write $p=p_{-\sigma,e}$ and denote
its running minimum by $q$. The narrow bump still produces
a large slope of $p$, because the average of the profiles
is fixed. The crucial point is that it now \emph{raises} $p$,
so the running minimum hardly changes there.

Outside $I_\sigma$ we have $|p'|=O(K^4)$ by
\eqref{eq:bump-bounds} and $\eta_{-\sigma}=W$.
The contribution there to $\int p'\,\dd q$ is $O(K^4)$,
since $-2\le p\le0$ and $q$ is nondecreasing.
On $I_\sigma=[v_1,v_2]$ we have $|p'|=O(\eta^{-1})$,
$p(t)\ge t-1-O(\eta)$, and $p(v_2)=v_2-1+O(\eta)$.
As $q(v_1)=\min\{q(v_2),\min_{I_\sigma}p\}$,
\[
   0\le q(v_2)-q(v_1)\le p(v_2)-\min_{I_\sigma}p
                              \le v_2-v_1+O(\eta)=O(\eta).
\]
Thus $I_\sigma$ contributes only $O(1)$ to $\int p'\,\dd q$.
Since $\eta^{-1}=K^{12}$, the side with the narrow downward
bump has the larger action. It is the positive side on
$e_2=0$ and the negative side on $e_2=1$.
\end{proof}

\subsection{Interpolation by an odd polynomial}
\begin{proof}[Proof of Proposition~\ref{prop:restricted}]
Fix $K=\max\{m+J,K_*\}$ with $K_*$ a sufficiently large absolute
integer for the preceding estimates. Use the scales
\eqref{eq:excursion-scales} and take
\begin{equation}\label{eq:restricted-field}
  \begin{aligned}
      F(\sigma\sqrt{2t})&=M_k p_{\sigma,e}(t)+G_k(\sigma\sqrt{2t}),\\
      G_k(x)&=\sqrt{k}\,x^D+x^5 V_k(x^2/2).
  \end{aligned}
\end{equation}
The background term is a polynomial in $x$ by
\eqref{eq:restricted-profiles}. Its even part is $M_k(x^2/2-1)$.
In $x$, the degree contributed by $h_0^2$ is at most
$2(8K+5)\nu_A(r_A-1)$ and the degree of the odd polynomial
from $h_{1,e}$ is at most $2K^{76}+7$. We will choose $V_k$ of
degree at most $r_A\nu_A$. Thus it suffices to take $D$ odd with
\[
         D>\max\bigl\{2(8K+5)\nu_A(r_A-1)+2K^{76}+9,\,
                            5+2r_A\nu_A\bigr\}.
\]
Since $K_*$ is absolute, this holds for $D\ge C(m+J)^{76}$
with a sufficiently large absolute $C$, including the possible
rounding of $m$. Then $F$ has leading coefficient $\sqrt{k}$,
and \eqref{eq:profile-average} holds because $G_k$ is odd.

At each contact $t_i$ there is exactly one sign
$\sigma_i=-h_0(t_i)$ for which $p_{\sigma_i,e}$ vanishes.
For each $\sigma$, assign the maps of $A_\sigma$ to distinct
contacts with $\sigma_i=\sigma$, in order of decreasing $t_i$.
Prescribe the Taylor polynomial of $G_k(\sigma_i\sqrt{2t})$
at $t_i$ through order $r_A-1$ to be
\[
    R_{i,k}(t)=
    \begin{cases}
       -Q_i\bigl(k(t_i-t)/c_i\bigr) &
                    \text{if }\Psi_{c_i,Q_i}\text{ is assigned to }t_i,\\
       -k^2 & \text{if }t_i\text{ is unused}.
    \end{cases}
\]
This is possible since $\deg Q_i\le m<r_A$ and the data are
prescribed on only one side at each point. More precisely, take
the Taylor coefficients through order $r_A-1$ of
\[
     \frac{R_{i,k}(t)-\sqrt{k}\,(\sigma_i\sqrt{2t})^D}
          {\sigma_i(2t)^{5/2}}
\]
as the corresponding coefficients of $V_k$ at $t_i$. Prescribe
also $V_k(1)$ so that $G_k(\sqrt{2})=0$. These are $r_A\nu_A+1$
Hermite interpolation conditions at distinct points, determining
a polynomial of degree at most $r_A\nu_A$. Its coefficients are
$O(k^m)$ since the data are $O(k^m)$ and the interpolation
matrix is fixed. From now on the constants may depend on the
words, $K$ and $D$, but are uniform on the square of parameters.

The normalized profiles $P_{\sigma,k,e}=F_\sigma/M_k$ converge to
$p_{\sigma,e}$ in $C^2[0,1+\delta]$ since the odd correction
is divisible by $x^5$ and has coefficients $O(k^m)$.
By oddness and the interpolation at $1$, both finite profiles
vanish at $1$. The limiting slopes there equal one. By
compactness, we can take $t_*<1$ larger than every contact and
$\delta>0$ small enough that both finite slopes exceed $1/2$
on $[t_*,1+\delta]$ for large $k$. Together with the gap above
the minima proved in Lemma~\ref{lem:restricted-signs}, this verifies
\eqref{eq:profile-hyp}.

\emph{Size of the contact neighborhoods.}
Let $B=1+\sup_{\sigma,e}\|p_{\sigma,e}'\|_{C^0[0,1]}$.
Around each contact take the closed interval
$N_i=[t_i-d_i,t_i+d_i]$ with
\[
    d_i=\frac13\min\left\{t_i-3/5,\ t_*-t_i,\
              \min_{j\ne i}|t_i-t_j|,\ \frac{1-t_i}{B}\right\}.
\]
These radii are positive and independent of $e,k$. The intervals
are disjoint and contained in $(3/5,t_*)$. On $N_i$ the quotient
\[
            \frac{(1-t)(1+\sigma_i h_0(t))}{|t-t_i|^{r_A}}
\]
extends continuously across $t_i$ with strictly positive value
by the exact even order of the contact. It is positive on the
rest of $N_i$ as well. The second factor in the factorization
of $1+\sigma_i h_e$ following \eqref{eq:restricted-profiles}
lies between $0.1$ and $1.9$. Taking bounds for the quotient
on the finitely many intervals therefore gives constants
$\gamma_1,\gamma_2>0$ independent of $e,k$ such that
\[
   \gamma_1|t-t_i|^{r_A}\le -p_{\sigma_i,e}(t)
                 \le \gamma_2|t-t_i|^{r_A}\qquad(t\in N_i).
\]

\emph{On the side of contact.}
The coefficients of $G_k$ are $O(k^m)$, its degree is fixed
and $N_i$ stays away from zero. The derivatives of
$G_k(\sigma_i\sqrt{2t})$ through order $r_A$ are thus $O(k^m)$
on $N_i$. Taylor's theorem and the interpolation conditions give
\[
    |G_k(\sigma_i\sqrt{2t})-R_{i,k}(t)|
                   \le C_1 k^m |t-t_i|^{r_A}\qquad(t\in N_i)
\]
with a common $C_1$. Adding the background gives
\[
    F_{\sigma_i}(t)-R_{i,k}(t)
             \le -(\gamma_1 k-C_1) k^m |t-t_i|^{r_A}.
\]
Hence $F_{\sigma_i}\le R_{i,k}$ throughout the fixed interval
for $k>C_1/\gamma_1$. At an unused contact this gives
$F_{\sigma_i}\le-k^2$. At an assigned contact,
$R_{i,k}=-Q_i(v)$ with $v=k(t_i-t)/c_i$. The growth of $Q_i$
gives the tail bound in \eqref{eq:local-profile} all the way
to $|v|=k d_i/c_i$. For each fixed $V>0$, on $|v|\le V$
we have instead
\[
      |F_{\sigma_i}(t)+Q_i(v)|
        \le (\gamma_2 k+C_1) k^m(c_i V/k)^{r_A}
        =O_V(k^{-1}),
\]
since $r_A=m+2$. This proves the local convergence in
\eqref{eq:local-profile} uniformly in $e$.

\emph{On the opposite side.}
The prescribed average gives $p_{-\sigma_i,e}(t_i)=2(t_i-1)$.
By the choice of $d_i$ we have, on $N_i$,
\[
    p_{-\sigma_i,e}(t)\le -2(1-t_i)+B d_i\le -(1-t_i).
\]
Since $|G_k(x)|=O(k^m)$ on $|x|\le\sqrt{2}$,
\[
          F_{-\sigma_i}(t)\le -\tfrac12(1-t_i)M_k
                        \qquad(t\in N_i)
\]
for all large $k$. On the closed set left in $[0,t_*]$
after removing the interiors of the $N_i$, both limiting
profiles are strictly negative. Compactness, including that
of the parameter square, gives $F_\sigma\le-\gamma_3 M_k$
there for some $\gamma_3>0$ and all large $k$. These bounds
cover everything outside the assigned intervals on each side.
Since $M_k\ge k^2$ for $k\ge1$, Lemma~\ref{lem:upper} applies.
It gives $B_\sigma\to A_\sigma$ in $C^1[a,b]$ uniformly in $e$.

\emph{Exact agreement of the lower intervals.}
For our fixed $K$, Lemma~\ref{lem:restricted-signs} gives a
number $b_K>0$ such that the $i$-th component of $\Xi$ is
at least $b_K$ on $e_i=0$ and at most $-b_K$ on $e_i=1$.
By Lemma~\ref{lem:lower}, the map $\Xi_k$ of
\eqref{eq:matching-map} satisfies
\[
           \sup_{e\in[0,1]^2}|\Xi_k(e)-\Xi(e)|<b_K/2
\]
for all sufficiently large $k$. Thus the face signs persist at
finite $k$. Project $e+\Xi_k(e)$ coordinatewise onto $[0,1]$.
This defines a continuous self-map of the square and Brouwer's
theorem gives a fixed point. A coordinate equal to zero would
strictly increase, and a coordinate equal to one would strictly
decrease. The fixed point is therefore interior. Each interior
coordinate has itself as its only preimage under projection,
so $\Xi_k(e)=0$.

Here the fixed points $e=e(k)$ need not tend to a specified
parameter. The profile construction ensures that $p_{\sigma,e}'(1)=1$
throughout the square for both signs. Together with the exact
matches \eqref{eq:lower-matches}, this is enough to apply
Lemma~\ref{lem:relabel} with $c_*=1$ for any such choices.
By Lemma~\ref{lem:closure} we obtain the required $N$ cycles
of \eqref{eq:scaled-lienard}.

Fix a sufficiently large $k$. Use $X=x$, $Y=(y-F(0))/\sqrt{k}$
and $\tau=\sqrt{k}\,\theta$, where $\theta$ is physical time.
The resulting system is \eqref{eq:model} with
$f(X)=(F(X)-F(0))/\sqrt{k}$. This polynomial is monic of
degree $D$, with even part $M_k X^2/(2\sqrt{k})$ and $f'(0)=0$.
\end{proof}

For an odd target degree $d$ take $D=d-2$. With the formula
of Lemma~\ref{lem:formula} and $h=\lceil\sqrt n\rceil$ in
Lemma~\ref{lem:words}, the logarithm of $C(m+J)^{76}$ is still
$O(n/\sqrt{\log n})$ by \eqref{eq:word-bounds}. The fixed power $76$
multiplies the logarithmic estimate by an absolute constant.
We can therefore use the choice \eqref{eq:choice}
after enlarging the constant in the degree requirement.
Lemma~\ref{lem:integer} preserves positivity
of the quadratic coefficient and every zero coefficient below $d$.
Since the new leading term is odd, this proves the last assertion of
Theorem~\ref{thm:main}.

\newpage

\subsection{Explicit constants}\label{sec:effective}

In both parts of Theorem~\ref{thm:main} we may take
\[
                  d_0=\bigl\lceil\exp(2^{16416})\bigr\rceil,
                    \qquad c=2^{-11}.
\]
With the extra condition on the even part we may take the same
$d_0$ and $c=2^{-18}$. Section~\ref{sec:scale} shows how large the exponents are at $d_0$.

\emph{Formula and words.}
Take $n\ge2^{16384}$. The grid side $2^{4096}$ is admissible in
\S2.2, so $g\ge2^{4096}$. The next side $g^2$ is too large,
giving $\log n<8\log g$.
The estimate following \eqref{eq:sumcost}, with $\xi_\ell<3$,
gives
\[
 \frac{\log S}{n}\le
    42\sqrt{\frac{8\log 2}{\log n}}
       \left(1+\frac{4\log_2 g}{g}\right)
       +\frac{96\log g}{g^2}
    \le\frac{200}{\sqrt{\log n}} .
\]
Indeed $4\log_2 g/g<1/2$ and $96\log g/g^2<1/\sqrt{\log n}$
by $\log g\le\sqrt g$. Set $h=\lceil\sqrt n\rceil$.
Even using the doubling bound of Lemma~\ref{lem:word-bracket},
the construction of Lemma~\ref{lem:words} gives
\[
 \begin{aligned}
   \log J&\le\log S+(2R+2)L_h\log 2+3\log R
                          \le\log S+60n^{3/4},\\
   \log m&\le\log(16 h^h 2^h)\le4\sqrt n\log n.
 \end{aligned}
\]
Here $R\le n^{1/4}$, $L_h=3h+4\le4\sqrt n$ and
$\lceil n/h\rceil\le h$. The chosen $J$ is at least $S$.
Since $\log n\le n^{1/8}$ in this range, the two sufficient
degrees satisfy
\[
 \begin{aligned}
   \log\max\{15SR^3+3,\ 4(m+3)J+12\}
         &\le\log(64mJR^3)\\
         &\le\log S+66 n^{3/4}\le 256 n/\sqrt{\log n}.
 \end{aligned}
\]

\emph{The quadratic even part.}
We check that $K_*=2^{40}$ suffices throughout this appendix.
Take the $C^j$ norm to be the maximum of the sup norms of the
derivatives of orders zero through $j$. For $K\ge K_*$, the
derivative formula for $u$ in the contact construction gives
\[
 \|u\|_{C^1[0,3/5]}\le40K(9/10)^{K-1},\qquad
 \|u'\|_{C^0[0,1]}\le40K .
\]
Indeed $t^3(1-t)$ has maximum $27/256>1/10$, derivative bounded
in absolute value by one, and $\beta=512/625<9/10$.
As $\nu_A\le4K$ and $r_A\le2K$, the bounds for $T_{\nu_A}'$
and $\Phi'$ give
\[
 \|h_0\|_{C^1[0,3/5]}\le2^{10}K^4(9/10)^{K-1}<K^{-30},
       \qquad \|h_0'\|_{C^0[0,1]}\le2^{10}K^4.
\]
The strict inequality follows from $(K-1)/10>34\log K+10\log 2$.

\newpage

The bumps are supported in $[1/32,1/2]$, where the $C^2$ norms of
$t^{-5/2}$ and $(1-t)^{-1}$ are at most $2^{26}$ and $16$.
Since $\|\chi\|_{C^2}\le32$ and the supports are disjoint,
the product rule gives $\|g_e\|_{C^2}\le2^{39}\eta^{-2}$.
The Bernstein bounds in the proof of \eqref{eq:restricted-approx}
and $\|t^{5/2}(1-t)\|_{C^1[0,1]}\le4$ give
\[
           \|h_{1,e}-b_e\|_{C^1[0,1]}\le2^{43}K^{-14}<\eta/4 .
\]
Since $\eta=K^{-12}$, the last inequality is equivalent to
$K>2^{45/2}$. This Bernstein error estimate imposes the largest
absolute threshold among the contact, bump and action estimates. We use $K_*=2^{40}$.
In particular $|h_{1,e}|<0.45$. Using $\|b_e'\|_\infty\le32/\eta$
in \eqref{eq:restricted-profiles} gives bounds $\eta$ and
$2^{12}K^4$, respectively, in \eqref{eq:bump-bounds}.
Each depth estimate in Lemma~\ref{lem:restricted-signs} therefore
has error at most $\eta$, and the rise across the narrow
downward bump is at least $0.125-2\eta>0.1$.
On the opposite side, in the notation of that proof,
$|p'|\le2^{13}K^4$ off $I_\sigma$ since the other half-width
is $W=10^{-3}$. On $I_\sigma$ we have $|p'|\le64/\eta$ and
$q(v_2)-q(v_1)\le4\eta$. Hence
\[
          \mathcal I_{-\sigma,e}\le2^{14}K^4+256
                   <0.01K^{12}\le\mathcal I_{\sigma,e}.
\]
This verifies the required signs. By the degree estimate after
\eqref{eq:restricted-field}, every odd $D\ge4K^{76}$ suffices.
In particular, $2^{3042}$ works as the constant in
Proposition~\ref{prop:restricted}, since $K\le2^{40}(m+J)$
even with $m$ on the right taken before rounding.

For our words $m$ is even and $m\ge h>2^{40}$, so $K=m+J$.
Taking $D=d-2$, it suffices that $d$ be odd and at least
$4K^{76}+2$. This threshold is at most $(4(m+3)J+12)^{76}$,
whose logarithm is at most $2^{15}n/\sqrt{\log n}$.

\emph{From degree to count.}
Take $C=256$ or $2^{15}$, respectively, in \eqref{eq:choice}.
If $v=\log d\ge2^{16416}$, then
\[
   n-1\ge \frac{v\sqrt{\log v}}{4C}\ge 2^{16384},
      \qquad \log n\ge\log v-\log(4C)\ge\tfrac12\log v .
\]
Consequently $Cn/\sqrt{\log n}\le v/\sqrt 2$ and
\[
           \log(2^n-1)>(n-1)\log 2>
                              \frac{v\sqrt{\log v}}{8C}.
\]
This gives the asserted constants. All remaining choices of
small or large parameters in the realization take place at
fixed degree. These bounds give no estimate of coefficient heights.

\clearpage

\section{Guide to the notation}\label{sec:notation}

The grid is built starting at stage zero. Reading the formula from the
root expands the tables in reverse order, from stage $\ell$ down to zero. The quantity $d$ always denotes
a field degree in the main bound. The smaller degree $D$ is used
before the integer dilation in \eqref{eq:integer}.

\medskip
\begingroup
\small
\renewcommand{\arraystretch}{1.15}
\noindent
\begin{tabular}{@{}p{.264\linewidth}@{\hspace{.018\linewidth}}p{.70\linewidth}@{}}
\multicolumn{2}{@{}l}{\textbf{The formula}\quad
\S\S\ref{sec:scalar}--\ref{sec:merge}}\\[1pt]
$n,\ D_n=2^n-1$ & Input bit length and degree of $P_n$.\\
$g,\ell,w,b,\lambda_n$ & Side of the digit array, number of halvings,
bits per digit, digit base and bits per initial edge label.\\
$h_p,\ h_*,\ L_u(T)$ & Row polynomials, their weighted sum and interpolation weights.\\
$e_0,e_1,\ L$ & Weights of two partition labels and their sum.\\
$B_{kq},\,H_{abcd},\,F_s$ & Pair polynomial, matching polynomial and its normalized coefficient.\\
$C_\sigma,\ U_j^s,\ V_j^s$ & Polynomial of partial row matchings and the two factors in the row decomposition.\\
$K_i,\ M_i,\ E_i$ & Vertex count, edge count and total edge weight at stage $i$.\\
$S,\ R$ & Products of sum arities and of product arities.\\
$k,r,t$ in \S\ref{sec:tau} & Number of summands, factors per product and maximum terms per factor.\\[5pt]
\multicolumn{2}{@{}l}{\textbf{The annulus}\quad \S\ref{sec:planar}}\\[1pt]
$u,\ A,\ \varepsilon$ & Small time parameter, straightening parameter and regularization parameter.\\
$N_\circ,\ \theta_j,\ I_j$ & Number of rational motions, their centers and windows.\\
$\alpha,\ \rho_0$ & Poisson pulse parameter and annulus thickness parameter.\\[5pt]
\multicolumn{2}{@{}l}{\textbf{Words of forward motions}\quad \S\ref{sec:words}}\\[1pt]
$h,p_i,\Pi_h,L_h$ & Number of moduli, the moduli, their product and number of fractions.\\
$A_\pm,\ b_s,\ J,\ m$ & Words, length factor per bracket, word length bound and profile degree bound.\\[5pt]
\multicolumn{2}{@{}l}{\textbf{The Li\'enard field}\quad
\S\ref{sec:classical} and Appendix~\ref{sec:restricted}}\\[1pt]
$k,\ M_k,\ \mu,\ \kappa$ & Parameter in $\dot y=-kx$, height scale $k^{m+1}$,
$k/M_k^2$ and $M_k/k$.\\
$t,\ w,\ s,\ T_\sigma(s)$ & $x^2/2$, $y/M_k$, height at the turn and position $t$ of the turn.\\
$P,\ p,\ q$ & Scaled profile, limiting profile and its running minimum.\\
$U,\ L,\ B_\sigma,\ \ell_\sigma$ & Upper and lower graphs, physical upper and scaled lower crossing heights.\\
$\rho_\sigma,\ \mathcal W_\sigma,\ \mathcal I_{\sigma,e}$ & Sensitivity $-\ell_\sigma'$, width $\int_a^b\rho_\sigma\,\dd s$ and limit of $-\mu\log\mathcal W_\sigma$.\\
$e\in\Theta,\ \Xi_k,\ \Xi$ & Tuning parameters, matching map and its limit.\\
$\phi_k,\ \Delta_k,\ \Pi$ & Change of label, failure of closure and first-return map.\\
$r_0,\ r_A,\ \nu_A,\ K,\ \eta$ & Contact orders in \S7 and A, contact count in A, size parameter and minimum bump half-width.\\
$\lambda_k,\ \Lambda,\ \lambda$ & Rescaling to a monic primitive, integer dilation and final quadratic coefficient.\\
$d_0,\ c$ in \S\ref{sec:scale} & Sufficient degree threshold and constant in \eqref{eq:count}.
\end{tabular}
\endgroup

\medskip
\noindent\emph{Use of artificial intelligence.}
OpenAI Codex was used to develop the mathematical arguments,
write and check the accompanying formal proof, review the
literature and prepare the manuscript.

\end{document}